\documentclass[10pt,a4paper]{article}
\usepackage[left=22mm,right=22mm,top=22mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}

\usepackage{titlesec}
\definecolor{ink}{HTML}{105559}
\definecolor{muted}{HTML}{466471}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Memory constraints and the cost of retaining the lowest scores in Robbins' problem},pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.0ex plus 0.5ex}{.7ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus 0.5ex}{.6ex}
\setlist{nosep,leftmargin=1.6em}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\numberwithin{equation}{section}
\title{Memory constraints and the cost of retaining the lowest scores in Robbins' problem}
\author{Wentao Meng (contributor)}
\date{15 December 2026}

\newcommand{\poly}{\mathsf{P}}
\newcommand{\Reg}{\mathcal R}

\newcommand{\Pois}{\operatorname{Pois}}

\newcommand{\cut}{\operatorname{cut}}
\newcommand{\run}{\operatorname{run}}
\newcommand{\slot}{\operatorname{raw}}

\newcommand{\calA}{\mathcal A}

\newcommand{\calI}{\mathcal I}

\newcommand{\sh}{\widehat h}

\newcommand{\HH}{\mathcal H}

\newcommand{\RR}{\mathbb R}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\allm}{\mathrm{all}}
\newcommand{\ph}{\varphi}
\newcommand{\tail}{\overline\Phi}
\newcommand{\qerr}{\mathcal Q}

\newcommand{\Aapp}{\mathcal B}

\begin{document}
{\noindent\small\color{muted} OPTIMAL STOPPING \enspace / \enspace RESEARCH PREPRINT\hfill 15 December 2026\par}
\vspace{0.7em}
{\noindent\LARGE\bfseries Memory constraints and the cost of retaining the lowest scores in Robbins' problem\par}
\vspace{0.55em}
{\noindent\color{ink} Wentao Meng, contributor \hfill \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}\par}
{\noindent\color{ink}\rule{\linewidth}{.7pt}\par}
\begin{abstract}
In Robbins' expected-rank problem we study the excess risk imposed by a bound on the information transmitted from the past. On the unit Poisson strip a restriction to $m$ states gives order $(1+\log m)^{-3}$ both at a single cut and throughout observation. We give related bounds for raw observations subject to a storage ceiling, and a lower bound $10^{-8}/l$ for one raw observation with $l$ auxiliary labels. When the retained observations must be the $k$ smallest, we obtain a leading term $2\kappa/(5k^2)$ in the continuously restricted model without labels. At a single cut the coefficient is expressed by a Gaussian quantization problem. We state finite-sample conditions separately.
\end{abstract}

\noindent{\small\textbf{Provenance.} This work was primarily generated with OpenAI Codex, which developed the mathematical arguments, prepared the manuscript and worked on the computational checks. A human has checked and understood some parts of the contribution. The results have not been externally refereed.}\par

\section*{Models and main assertions}
An observer must stop on one arrival, minimizing its expected rank among all observations. The smallest score has rank one. The input is either a unit-intensity Poisson process of time and height on $[0,1)\times [0,\infty)$ or $n$ sequential independent uniforms on $[0,n]$. In the former game selection is almost sure. In the latter the final score must be taken if necessary. Regret is expected rank minus the unrestricted optimum in the same game. We use the information convention of Rubtsov \cite{rub}. A clock, a fixed program and independent read-only randomness are free. The player does not have access to relative ranks except through the allowed state and current observation.

\paragraph{How much information is sufficient?}
Write $\ell(u)=1+\log(1+u)$. Section~1 gives, with absolute constants,
\[
 c\ell(m)^{-3}\le \mathcal R_{\rm cut}(m)\le\mathcal R_{\rm run}(m)\le C\ell(m)^{-3}.
\]
Here the restriction to $m$ possible messages applies only at time $1/4$ in the cut model and at every time in the running model. In the finite game the cut follows $\lfloor n/4\rfloor$ draws. The stated bounds apply there for sufficiently large $n$ with $n\ge C_0\ell(m)^{16}$. Bit complexity refers to transmitted state, excluding the cost of computing decisions.

A raw slot can retain its value, be cleared or take the current unaltered observation. With fixed numbers $k\ge2$ of slots and $l\ge1$ of auxiliary labels, permitting writes only up to height $B$ gives order $\ell(B)^{-3}$ on the strip, and $\ell(\min(B,n))^{-3}$ in the finite model for large $n$. The height ceiling governs storage, not acceptance. Lower bounds permit retaining the dates of the stored observations. The upper construction needs two slots and no dates or auxiliary labels. The estimates refine the qualitative and quantitative comparisons of \cite{rub}. Sections~2--10 supply the policy, trajectory and transfer estimates. The next sections treat one slot with auxiliary labels, restrictions to the lowest observations, and an explicit one-slot lower bound.

\paragraph{Which observations are retained?}
For the unrestricted optimizer let $T,Y$ denote time and height. Put $\kappa=\lim_{s\downarrow0}s^{-2}\Pp(T>1-s)=\E Y/2$ as in \cite{sinana}. Suppose the state must consist of the $k$ lowest past heights and their original dates, in canonical order. With this restriction throughout and no auxiliary labels, the limiting value of $k^2$ times optimal regret is $2\kappa/5$. If the restriction applies only at a fixed $0<\tau<1$ with $l$ possible labels chosen at that time, the corresponding constant is $4\kappa\tau^3 Q_l$. Here $Q_l$ is the minimum mean squared error with $l$ representative vectors for the Gaussian sequence $(G_j/\alpha_j)_{j\ge1}$, with independent standard normals $G_j$ and $\tan\alpha_j=\alpha_j$ in $(j\pi,(j+1/2)\pi)$. In particular $Q_1=1/10$. The limits fix $l$ before sending $k$ to infinity. These constants concern the Poisson problem.

\paragraph{Proof organization and numerical checks.}
The proof of the leading constants uses the estimates obtained earlier in this paper. We retain separate notation for the two comparisons. The scripts \texttt{register\_gap.py} and \texttt{lowest\_spectrum.py} in the ancillary directory check scalar estimates and illustrate the spectral calculation. The latter uses NumPy and SciPy. These diagnostics do not establish the asymptotic theorems.
\clearpage
\noindent{\color{muted}Detailed arguments and proofs}\par

\linespread{1.04}\selectfont
\renewcommand{\proofname}{Proof}
\section*{Part I. Rates of regret under memory constraints}
\section{Problem and results}
We observe $n$ independent uniform random variables in sequence and must select one upon arrival, without recall. The cost is its rank in the full sample, with rank one assigned to the smallest value. We use the interval $[0,n]$, a choice that leaves ranks unchanged. In the infinite limiting model, points arrive according to a unit-intensity Poisson process on $[0,1)\times[0,\infty)$. The first coordinate is time and the second is height. One must select an arrival almost surely. Its rank is one plus the number of points strictly below it in the entire strip.

Let $V_n,V$ denote the respective infima of expected rank with unrestricted memory. The \textbf{regret} of a rule is its expected rank minus the unrestricted infimum in the same model. This quantity measures the cost of restricting memory. We follow the conventions of Rubtsov \cite[Section~2]{rub}. The clock, a fixed decision program and an independent read-only random seed are free. The player has no separate access to the current relative rank. All information from the past must pass to the next decision through the specified state.

\begin{itemize}
\item $\Reg_{\cut}(m)$. Only at time $1/4$ must the rule, if still active, have at most $m$ possible states. Memory is unrestricted before and after this cut. In discrete time the cut follows the first $\lfloor n/4\rfloor$ observations.
\item $\Reg_{\run}(m)$. The rule has at most $m$ possible states throughout.
\item $\Reg_{\slot}(B;k,l)$. There are $k$ slots. Each may retain its value, be cleared or store the current observation unaltered. Only values at most $B$ may be written. There are also $l$ possible auxiliary labels. For the lower bound, each stored observation may carry its original date. The upper bound uses just two slots, without dates or labels. The ceiling applies only to writes. Any observation may be selected.
\end{itemize}
Each symbol denotes the infimum of regret over the corresponding class of rules. We use the superscript $(n)$ for the discrete versions. All rules are measurable. We take natural logarithms and write $\ell(x)=1+\log(1+x)$.

\begin{theorem}[Inverse cubic rate]\label{mr:theorem}
There are absolute positive constants $c,C$ such that for every integer $m\ge1$,
\begin{equation}\label{mr:r1}
 c\,\ell(m)^{-3}\le\Reg_{\cut}(m)\le\Reg_{\run}(m)\le C\,\ell(m)^{-3}.
\end{equation}
For fixed integers $k\ge2,l\ge1$ and all $B\ge0$,
\begin{equation}\label{mr:r2}
 c_{k,l}\,\ell(B)^{-3}\le\Reg_{\slot}(B;k,l)\le C\,\ell(B)^{-3}.
\end{equation}
Here $c_{k,l}>0$. The discrete model also satisfies \eqref{mr:r1}, possibly with different constants, for $n$ sufficiently large with $n\ge C_0\ell(m)^{16}$. In the discrete version of \eqref{mr:r2}, replace $B$ in both bounds by $\min(B,n)$. The resulting bounds hold uniformly for all sufficiently large $n$.
\end{theorem}

Thus, even for compression at a single cut, achieving regret at most $\varepsilon$ requires a number of bits of order $\varepsilon^{-1/3}$. The same order suffices throughout the game. In the raw storage model, two slots can encode these bits through the intervals containing the stored observations, provided sufficiently high observations are available for storage. The theorem measures information and excludes the running time of the decisions and the size of the fixed program. We do not determine the optimal multiplicative constants or claim that the exponent 16 in the discrete condition is critical.

In addition to Theorem~\ref{mr:theorem}, Theorem~\ref{mr:single} shows that on the Poisson strip, with one raw slot, no height ceiling and $l$ auxiliary labels, the optimal regret has order $1/l$. Theorem~\ref{mr:lowest-thm} treats a restriction on the content of memory. If only the $k$ smallest past values and their dates are stored, together with a fixed finite number of labels, the optimal regret has order $k^{-2}$.

\subsection{Relation to earlier work}
Rubtsov \cite[Theorems~1--3]{rub} proved that two raw slots suffice and obtained lower bounds for compression at one cut and for storage with a height ceiling. In particular the optimal regret decays more slowly than any fixed inverse power. Section~9 of that paper asks for the two optimal rates. We use both of its central constructions, probing old observations with future arrivals and encoding a histogram by the intervals containing high observations. The new estimates must handle both a growing number of observations as the required accuracy increases and decisions made ever closer to the horizon. OpenAI Codex took the lead in developing the arguments below. They have not undergone external peer review or formal verification.

\subsection{Origin of the cubic exponent}
Let $H$ be of the same order as the number of bits available. At heights in $[H,2H]$ there are about $H$ old points. The decisions for which they matter most occur with about $1/H$ units of time remaining. The probability of still being active then is of order $H^{-2}$. As the arrival height crosses an old point, the immediate cost changes by one rank, while the continuation cost changes by about $H^2$ ranks per unit time. Thus the time window in which that old point can be distinguished has length of order $H^{-2}$. The product of the three factors is $H\cdot H^{-2}\cdot H^{-2}=H^{-3}$. For the upper bound, the total contribution from all other height ranges must have at most this order. For the lower bound, the probes at these times must work jointly with the survival event.

\section{Conditional decisions and successive losses}\label{mr:policy}
Let $h$ be a locally finite multiset of past heights and put $N_h(x)=\#\{z\in h:z<x\}$. We consider only histories for which $N_h(x)\le C_h(1+x)$. Let $F(r,h)$ be the minimum expected rank in a fresh problem with $r>0$ units of time remaining and the old points included in the ranking. At an arrival of height $y$, the difference between the two conditional costs is
\begin{equation}\label{mr:gap}
 D(r,h,y)=F(r,h+\delta_y)-[1+N_h(y)+ry].
\end{equation}
Here $\delta_y$ denotes the addition of an old point at height $y$. One should stop if $D>0$ and continue if $D<0$. For fixed history, $F(r,h+\delta_y)$ is nonincreasing in $y$, and a change in $y$ alters the value by at most $r|\Delta y|$. Indeed, under any given rule a change of rank requires a future point in the interval swept out by the moving height. Likewise, adding one old point increases $F$ by at most one. The gap $D$ is strictly decreasing in $y$, with a decrease of at least $r$ times the height difference.

\subsection{Existence of an optimal rule}
We give the argument for the version used here. See also Gnedin \cite[Proposition~10]{gnedin}. Write $C=1+N_h(y)+ry$ for the current conditional cost of stopping. For any rule that stops almost surely, the expected rank equals $\E C$ evaluated at the selected point, by independence of the Poisson increments after selection. Rules of finite expected rank exist. For instance, when the remaining time is $v$, take the first point below $2/v$, as discussed in the next section.

Fix a positive integer $K$. First replace the conditional cost by $\min(C,K)$ and allow the player to make no selection at a cost of $K$. If the game is forced to end with $\eta>0$ units of time left at a cost of $K$, all arrivals worth selecting satisfy $y\le K/\eta$. Higher points neither affect the conditional costs of these candidates nor provide information about the future. This finite-intensity problem admits a recursion at the next arrival. More precisely, first allow at most $j$ such arrivals, after which the cost is $K$. Then let $j\to\infty$. The error is at most $K$ times the probability of more than $j$ arrivals. The conditional value is measurable. The optimal action is to stop only if strictly better than continuing, with ties resolved by continuation. Applying the recursion to the first $j$ actions and passing to the limit using the same tail bound shows that this rule attains the value with the cutoff.

As $\eta\downarrow0$, the values decrease to the value $F_K$ of the problem with cost truncation alone. Indeed, for any rule the expected cost with the early cutoff converges to its truncated expected cost by bounded convergence. In a fresh game of duration $r$, all points with $C<K$ in the first half have height at most $2K/r$. In the second half all such points lie no higher than the $K$th smallest height from the first half. Thus there are almost surely only finitely many candidates of this kind. For $C<K$, the set of ties contains at most one height for each fixed time and past, since the continuation value is nonincreasing in the current height. The Mecke formula for Poisson processes excludes such ties almost surely. Hence the choices under the cutoff rules converge almost surely to the first point with $C<F_K(v,h_{\rm now}+\delta_y)$, with payment $K$ if none exists. Bounded convergence gives optimality.

Finally, $F_K$ increases with $K$ and is bounded above by the unrestricted infimum. Write $F_*=\lim_K F_K$. The strict acceptance sets increase to the set $C<F_*(v,h_{\rm now}+\delta_y)$. On each time interval bounded away from the horizon, this last set has a finite upper bound on height along the realized path. Indeed, the past counts on that path admit a uniform linear bound, the simple rule of the next section gives a uniform upper bound on the continuation value, and $C\ge vy$. If no point ever qualifies, every truncated rule makes no selection and pays $K$, which tends to infinity. By Fatou's lemma this event cannot have positive probability. If there is a first qualifying point, all sufficiently large truncations select it. Fatou's lemma then gives an expected cost of at most $F_*$ for the resulting rule. Hence $F_*=F$ and the strict rule defined by \eqref{mr:gap} is optimal. The construction yields a measurable version in $(r,h)$, using the usual measurable structure on locally finite counting measures for all histories.

\subsection{Comparing two rules through local errors}
Let $\pi$ be any rule specifying an action at each arrival from the observed history. A disagreement occurs if the rule is still active and its action differs from that prescribed by \eqref{mr:gap}. Then
\begin{equation}\label{mr:perfdiff}
 \E R_\pi-V\le
 \E\sum_{\substack{(t,y)\ \text{active arrival}\\\text{with disagreement}}}
 |D(1-t,h_t,y)| ,
\end{equation}
where $h_t$ is the actual history just before time $t$. We use this inequality for rules that stop almost surely and whose disagreements while active are locally finite. For the proof, let the $j$th intermediate rule follow the original rule along its path through the first $j$ disagreements and then follow the optimal rule. Rule 0 is optimal. When two consecutive rules reach the $j$th disagreement on their common path, the difference in conditional costs is exactly $|D|$. It is zero if they never reach it. Sum these differences and apply Fatou's lemma, using the finiteness of the number of disagreements before the original rule stops, to obtain \eqref{mr:perfdiff}. In the upper bounds below, the heights at which a decision can lead to acceptance are bounded on each interval away from the horizon.

For the reverse direction a simpler statement suffices. Among specified observable actions, monitor the first error with $|D|\ge\gamma$. Adopting the optimal action at that point and following the optimal rule thereafter reduces the expected cost by at least $\gamma$ times the probability of detecting such an error. Thus
\begin{equation}\label{mr:lowerperf}
 \E R_\pi-V\ge\gamma\,\Pp(\text{at least one monitored error}) .
\end{equation}
Below we monitor all actual stops and all rejections within a bounded height range before a fixed cutoff time. The times of these actions are observable. After applying \eqref{mr:lowerperf} we may restrict the probability to a particular event without having to know at decision time whether the event occurs.

\section{Rate of change of the value near the horizon}\label{mr:slope}
Fix $\alpha=9/10$ throughout. Write $C,c$ for positive constants that may change from line to line. The symbol $\poly(z)$ denotes a fixed polynomial with positive coefficients that may be enlarged as needed, with $\poly(z)\ge1$. All these quantities are independent of the memory budget. Assume
\begin{equation}\label{mr:hist}
 |N_h(x)-b x|\le z(1+x^\alpha),\qquad x\ge0,\quad 0\le b\le2,\quad z\ge1 .
\end{equation}
Adding one old point requires only an increase of one in $z$.

\subsection{Comparison with a height cost}
With $r\le1$ units of time remaining, suppose the player may pay $M$ at the horizon and pays only the height when stopping at a new point. The optimal value is
\[
 u_M(r)=2/(r+2/M).
\]
Indeed, points above $M$ may be ignored. Recursion at the first arrival gives
$u_M'(r)=-\int_0^M(u_M(r)-x)_+\dd x=-u_M(r)^2/2$ with initial value $M$. Thus any almost surely stopping rule choosing height $Y$ satisfies $\E\min(Y,M)\ge u_M(r)$ and $\E Y\ge2/r$.

Consider the simple rule that, with $v$ units of time remaining, takes the first point satisfying $y<2/v$. Under this rule, the probability of surviving to $v$ is $(v/r)^2$. The remaining time $v$ at selection has density $2v/r^2$, and the conditional height is uniform on $[0,2/v]$, so $\E Y=2/r$. The expected rank among the new points is at most 3. Indeed, augmenting the earlier Poisson points in the rejection region to an unconditional process gives $1+r\E Y=3$. Consequently
\begin{equation}\label{mr:Vupper}
 F(r,h)\le 3+2b/r+z(1+(2/r)^\alpha).
\end{equation}
If $1/4\le b\le2$, then
\begin{equation}\label{mr:V}
 |F(r,h)-2b/r|\le\poly(z) r^{-\alpha},\qquad
 \E Y_*\le 2/r+\poly(z) r^{-\alpha},
\end{equation}
where $Y_*$ is the height of the optimal selection. From $N_h(x)\ge bx/2-\poly(z)$ and \eqref{mr:Vupper} we get $\E Y_*\le\poly(z)/r$. Now use
$F\ge b\E Y_*-z(1+(\E Y_*)^\alpha)$ and the lower bound on expected height to obtain both inequalities.

As for the decision threshold, if $b\ge1/4$ or $r\ge1/4$, one should accept all heights below
$(2/r-\poly(z)r^{-\alpha})_+$ and reject all heights above
$2/r+\poly(z)r^{-\alpha}$. When $b\ge1/4$, at $y=2/r$ both costs differ from $2b/r$ by at most $\poly(z)r^{-\alpha}$. For $r$ and $\poly(z)r^{1-\alpha}$ sufficiently small, \eqref{mr:hist} and \eqref{mr:V} give opposite signs at $y=2/r\pm\poly(z)r^{-\alpha}$. If $r^{-1}$ is itself bounded by a fixed polynomial in $z$, we need only the lower bound $1+ry$ and \eqref{mr:Vupper}, enlarging the polynomial as necessary. This also covers $r\ge1/4$.

\begin{lemma}[Two-sided rate for a fixed history]\label{mr:deriv}
If $1/4\le b\le2$, there exists $r_*(z)=1/\poly(z)>0$ such that for $0<s\le r_*(z)$ and $0<d\le s$,
\begin{equation}\label{mr:d}
 c\,d/s^2\le F(s,h)-F(s+d,h)\le C\,d/s^2.
\end{equation}
These estimates also hold uniformly after the addition of any one specified old point, upon reducing $r_*$.
\end{lemma}
\begin{proof}
Choose $r_*$ small enough that \eqref{mr:V} gives
$F(s,h)\ge 3b/(2s)$, $F(s,h)\le 5/s$ and $\E Y_*\le3/s$. In the longer problem, during the extra initial interval of length $d$ take the first point below $\eta/s$, where $\eta>0$ is a sufficiently small fixed constant. If such a point appears, the contribution of the old history to the rank is at most $b\eta/s+z(1+(\eta/s)^\alpha)$. Conditional on the time and height of acceptance, the preceding part of this initial interval contains no lower point. Hence the conditional cost from new points is at most $1+2\eta$. The total falls short of $F(s,h)$ by at least $c_1/s$. Otherwise ignore the initial interval and apply the optimal rule for the shorter problem over the remaining time $s$. Then the initial interval contains only high points, contributing at most $d\E Y_*\le3d/s$ to the mean rank. The expected saving therefore satisfies
\[
 F(s,h)-F(s+d,h)\ \ge\ (1-\ee^{-\eta d/s})c_1/s-3d/s\ge c\,d/s^2,
\]
where we reduced $r_*$ once more in the last step.

Conversely, if the rule does not stop in the extra initial interval, the conditional expected cost in the remaining game is at least $F(s,h)$, since ignoring additional old points can only reduce cost. To stop in the initial interval at lower cost than $F(s,h)$ requires $N_h(y)<5/s$, hence $y\le C_1/s$ by \eqref{mr:hist}. The probability of such an arrival is at most $C_1d/s$, and the saving in each case is at most $5/s$. This proves the upper bound.
\end{proof}

We also have global monotonicity. For fixed past history, $F(r,h)$ is nonincreasing in $r$. Dividing time by $r$ and multiplying height by $r$ returns the future process to the unit strip without changing ranks, with all old heights multiplied by $r$. Moving old points up can only reduce cost. Thus, along a history on which the player is still active, the continuation value is nondecreasing in calendar time. Each point added to the history also makes a nonnegative contribution.

\section{Survival probability and density of the selected height}\label{mr:envelope}
\subsection{A simultaneous count bound for all times and heights}
For the Poisson process on the unit strip or any fixed measurable subset, write $N_t(x)$ for the count of points before time $t$ below height $x$. Let
\[
 Z=1+\sup_{t\in[0,1],\,x\ge0}
 \frac{|N_t(x)-\E N_t(x)|}{1+x^\alpha}.
\]
There are absolute constants such that $\Pp(Z>z)\le C\exp(-cz)$. Indeed, first take $x=j$ to be a positive integer. The compensated count $N_t(j)-\E N_t(j)$ has independent increments in time, with total intensity at most $j$. Applying the maximal inequality to the two exponential martingales with opposite signs and using, for $|\theta|\le1$, the bound $\ee^\theta-1-\theta\le\theta^2$ gives
\[
 \Pp\!\left(\sup_t|N_t(j)-\E N_t(j)|>v\right)
 \le 2\exp[-c\min\{v^2/j,v\}].
\]
Substitute $v=z(1+j^\alpha)$ and sum over $j\ge1$. The magnitude of the exponent grows at least as fast as $czj^{2\alpha-1}$. Monotonicity and an increase in the mean of at most one fill the gaps between consecutive integers. Left and right limits handle the distinction between strict and nonstrict counts.

Conditional on the absence of points in a deterministic region, the process outside remains Poisson with its original intensity. If the area removed within the height range $[0,x]$ is at most $C_0(1+\log(1+x))$, the same exponential tail bound holds for $Z$ defined using the \emph{original mean before removal}, with constants depending only on $C_0$. Adding any fixed number of points also increases $Z$ by at most the corresponding constant. These facts avoid an extra logarithmic factor in the survival estimates.

\subsection{Stratification by the size of the fluctuations}
Let $\mathcal A(v)$ denote the event that no selection has been made by remaining time $v$. Consider the optimal rule starting with $r\le1$ units of time left and initial history $h$, where $h$ satisfies \eqref{mr:hist} with either $1/4\le b\le1$ or $b=1-r$. Let $Z$ be the fluctuation variable defined above for the new points from this time onward. At any later state with $v$ units of time left, the slope parameter is $b+r-v$, so the threshold conditions of the previous section hold. On $j\le Z<j+1$ a lower bound for the threshold is
\[
 L_j(v)=\left(2/v-P_jv^{-\alpha}\right)_+,\qquad P_j=\poly(z+j).
\]
Thus survival to $s\le r$ in this stratum requires a void in the deterministic region $s<v\le r,\ 0\le y<L_j(v)$. Its area is at least
\begin{equation}\label{mr:void}
 2\log(r/s)-C\log(2+P_j).
\end{equation}
Indeed, from $v=0$ to $v_0=\min(r,P_j^{-1/(1-\alpha)})$ the integral of the correction $P_jv^{-\alpha}$ is bounded by an absolute constant, and the omitted area over $[v_0,r]$ is at most $2\log(r/v_0)$. The stated bound holds even if $s>v_0$. On the other hand, the area removed below height $x$ is at most
$\int_0^1\min(x,2/v)\dd v\le C(1+\log(1+x))$. First computing the void probability and then applying the conditional tail bound of the preceding subsection gives
\begin{equation}\label{mr:surv}
 \Pp(\mathcal A(s),\,j\le Z<j+1)
 \le C\poly(z+j)\ee^{-cj}(s/r)^2 .
\end{equation}
The void region depends on $j$ but is deterministic for each stratum. No independence between survival and the empirical counts is required.

\begin{lemma}[Density of the selected height]\label{mr:density}
The height selected by the preceding optimal rule has a density $p_{r,h}(x)$ satisfying, almost everywhere,
\begin{equation}\label{mr:weight}
 p_{r,h}(x)\le \poly(z) W_r(x),\qquad
 W_r(x)=\min\{r,\ r^{-2}x^{-3}\}.
\end{equation}
\end{lemma}
\begin{proof}
By the Mecke formula for Poisson processes the density is the integral over $0<v\le r$ of the probability that the player is still active just before the specified time and would accept an inserted point of height $x$ at that time. Only the history before insertion matters. To use $Z$ we may examine each possible insertion on an independent original path, excluding the probe from $Z$. In stratum $j$, acceptance requires $x\le 2/v+P_jv^{-\alpha}\le(2+P_j)/v$. Hence by \eqref{mr:surv} this stratum contributes at most
\[
 C\poly(z+j)\ee^{-cj}
 \int_0^{\min(r,(2+P_j)/x)} (v/r)^2\dd v
 \le \poly(z+j)\ee^{-cj} W_r(x).
\]
Summing over $j$ proves the claim. In particular, under a fixed count bound on the old history, $\E(Y_* - M)_+\le C r^{-2}/M$.
\end{proof}

The Mecke formula for Poisson processes used here is $\E\sum_{p\in\Pi}f(p,\Pi\setminus\{p\})=\int\E f(p,\Pi)\dd p$ for nonnegative measurable functions. To prove it, condition on the number of points in a bounded window and use their conditional independence and uniformity, then extend by monotone convergence. Iteration over distinct points gives the two-point version.

\section{Encoding the past with a linear number of bits}\label{mr:code}
\subsection{Partition by height}
Take an integer $H\ge2$, assumed for convenience to be a power of two. Set the height cutoff at $M=H^3$ and write
\begin{equation}\label{mr:grid}
 d_H(x)=
 \begin{cases}
 ((1+x)/H)^5,&0\le x<H,\\
 (x/H)^{5/4},&x\ge H.
 \end{cases}
\end{equation}
Divide each of the intervals $[0,1)$ and $[2^i,2^{i+1})$ ($1\le2^i<M$) into cells of equal width within the interval, comparable to $d_H$ at the left endpoint of the interval. Specifically, take the number of cells to be the interval length divided by that value, rounded up. Thus each cell $I$ and each $x$ in it satisfy $|I|\asymp d_H(x)$ with constants independent of $H$. Use a fixed half-open convention at finite endpoints. The partition is finer at low heights because decisions there have more influence.

Move every past point of height in $[0,M)$ to the right endpoint of its cell. Ignore the old points above $M$ and, at time $t>0$, replace them by the deterministic sequence $M+i/t$ ($i=1,2,\ldots$), taken to be empty at $t=0$. Denote the true and surrogate histories by $h_t,\sh_t$. The clock and cell counts fully determine the surrogate history. At each arrival of height $y$, the ideal rule computes $D(1-t,\sh_t,y)$ and accepts only if this is strictly positive. Each comparison uses the value for the surrogate history with \emph{full information available thereafter}. At subsequent arrivals the comparison is made afresh using the current counts.

Take the fluctuation variable $Z$ of Section~\ref{mr:envelope} for the full original strip. On the same path, simultaneously for all $t,x$,
\begin{align}
 |N_{\sh_t}(x)-tx|&\le C Z(1+x^\alpha),\label{mr:surrogate}\\
 |N_{h_t}(x)-N_{\sh_t}(x)|&\le e(x):=
 \begin{cases}
  \#\{\text{points of height in }I_x\text{ over the full time interval}\},&x\le M,\\
 2Z(1+x^\alpha)+2,&x>M .
 \end{cases}\label{mr:count-error}
\end{align}
At a cell boundary, $I_x$ may be the union of the two adjacent cells. The first inequality uses $d_H(x)\le C(1+x^\alpha)$ for $x\le H^3$. Indeed, on $H\le x\le H^3$ we have $(x/H)^{5/4}\le x^{5/6}$. For $x>M$ a more useful estimate is
\[
 \sup_{t\le1}|N_{h_t}(x)-N_{\sh_t}(x)|
 \le 1+\sup_{t\le1}|N_t((M,x))-t(x-M)| .
\]
Henceforth we replace the second branch of \eqref{mr:count-error} by this smaller quantity, retaining the notation $e(x)$. The bounds hold on a set of probability one. The original process has no points on deterministic cell boundaries.

\subsection{Number of states}
For cell widths $d_I=|I|$ and counts $n_I$, define the cost of the count vector by
\[
 J(\mathbf n)=\sum_I[\log(1+d_I)+n_I\log(1+1/d_I)] .
\]
$J$ is nondecreasing in every count, and $\sum_{\mathbf n}\exp(-J(\mathbf n))=1$ over all nonnegative integer vectors, by the geometric series in each cell. Thus when $J\le C_1H$ there are at most $\exp(C_1H)$ possible count vectors.

Over the entire time interval the cell counts are independent with laws $\Pois(d_I)$. Taking $\theta=1/10$ yields
\begin{equation}\label{mr:mgf}
 \log\E\ee^{\theta J}=
 \sum_I\{\theta\log(1+d_I)+d_I[(1+1/d_I)^\theta-1]\}\le C_2 H .
\end{equation}
For $d_I\le1$ each term is at most $C d_I^{1-\theta}$, and the sum is bounded by
$C\int_0^H((1+x)/H)^{-5\theta}\dd x+CH$. For $d_I>1$ each term is at most $C(1+\log d_I)$, and the sum is bounded by
\[
 CH+CH\int_1^\infty (1+\log u)u^{-5/4}\dd u
\]
Here one multiplies a bound per unit length by the cell width and uses $d_I\asymp d_H(x)$. Taking a sufficiently large fixed $C_1$, we deduce from \eqref{mr:mgf} that the probability of ever having $J>C_1H$ is at most $C\ee^{-cH}$. Although there are many cells at low heights, most are empty. The number of distinct count vectors determines the state count.

\section{Cost of compression by fluctuation stratum}\label{mr:risk}
\subsection{Second moment of the count error}
Define
\[
 G_H(x)=
 \begin{cases}
 ((1+x)/H)^{5/2},&x<H,\\
 (x/H)^{5/4},&x\ge H .
 \end{cases}
\]
We frequently use the following conditional law. Condition on a void in any deterministic region whose area below height $x$ is at most $C_0(1+\log(1+x))$. The remaining process is Poisson. Write $\E_0$ for expectation under this law, allowing also the case of no removal. Let $J_0$ count the points in a deterministic rectangle of area bounded by a fixed constant, or take $J_0=0$. We continue to compute $Z$ using the \emph{original mean} on the full strip. Then for $j\ge1$,
\begin{equation}\label{mr:weighted}
 \E_0\!\left[\ind_{\{Z\ge j\}}(1+J_0)e(x)^2\right]
 \le C\ee^{-cj}G_H(x)^2 .
\end{equation}
For $x\le M$ let $N$ be the total count in the one or two cells in question. Expand $N^2=N+N(N-1)$ and apply the Mecke formula for Poisson processes to insert one or two points. The insertions increase each of $Z$ and $J_0$ by at most two. The conditional exponential tail bound and Cauchy--Schwarz thus bound the remaining expectation by $C\ee^{-cj}$. The integration factors are at most $C d_H(x)$ and $C d_H(x)^2$, respectively, with sum at most $C G_H(x)^2$. Applying Cauchy--Schwarz directly to the rare event that a cell is nonempty would lose this order.

For $x>M$, applying the exponential martingale estimate of Section~\ref{mr:envelope} to $(M,x)$ and adding back the removed area gives $\|e(x)\|_{L^8(\Pp_0)}\le C(1+\sqrt x+\log(1+x))$. Since $x\ge H^3$, the right side is at most $C(x/H)^{5/4}$. Using the fourth moment of $1+J_0$, the second moment of $\ind_{\{Z\ge j\}}$ and the fourth moment of $e^2$ gives \eqref{mr:weighted}.

\subsection{Change in continuation value}
On $j\le Z<j+1$ both histories satisfy \eqref{mr:hist} with slope $b=t$ and error constant at most $C(1+j)$. This remains true after adding the same probe $y$ to both. Apply the optimal future rule for one history to the other, keeping the original history as input for all decisions. The difference in conditional ranks arises solely from the difference in the two old counts. Interchanging the histories and applying Lemma~\ref{mr:density} gives, for all $s=1-t$ and $y$,
\begin{equation}\label{mr:value-change}
 |F(s,h_t+\delta_y)-F(s,\sh_t+\delta_y)|
 \le \poly(j)\int_0^\infty W_s(x)e(x)\dd x .
\end{equation}
The future process for this comparison is drawn afresh. The quantity $e(x)$ on the right comes from the original path and serves only to bound the error for the fixed histories. It need not be independent of survival.

On a remaining-time interval $r/2<s\le r$ we have $W_s\le4W_r$. Write
\[
 A_r=\int_0^\infty W_r(x)e(x)\dd x,\qquad
 B_r=\begin{cases}(rH)^{-2},&rH\ge1,\\(rH)^{-5/4},&rH<1.\end{cases}
\]
Then
\begin{align}
 \int_0^\infty W_r(x)G_H(x)\dd x&\le C B_r,\label{mr:weighted2}\\
 \E_0[\ind_{\{Z\ge j\}}(1+J_0)A_r^2]&\le C\ee^{-cj}B_r^2.\label{mr:weighted3}
\end{align}
For the first inequality substitute $u=rx$, which gives the weight $\min(1,u^{-3})\dd u$. When $rH\ge1$, on $u<rH$ use $((r+u)/(rH))^{5/2}$, and on the remainder use $(u/(rH))^{5/4}$. Both integrals are $O((rH)^{-2})$. For $rH<1$, the function on the lower range is bounded by a constant, and $u^{5/4}$ is integrable against the weight on the upper range. For the second inequality, under the weighted measure $\ind_{\{Z\ge j\}}(1+J_0)\dd\Pp_0$ apply the integral triangle inequality to $A_r$ in the $L^2$ norm, then use \eqref{mr:weighted} and \eqref{mr:weighted2}. Moving the square directly inside the height integral would not give this estimate.

If the ideal rule errs at a probe $(t,y)$ inserted by the Mecke formula for Poisson processes, then
\begin{equation}\label{mr:margin}
 |D(1-t,h_t,y)|\le E_j(y,r):=e(y)+\poly(j)A_r
 \quad (r/2<1-t\le r,\ j\le Z<j+1).
\end{equation}
Indeed, the two conditional gaps have different signs, the immediate costs differ by at most $e(y)$, and \eqref{mr:value-change} bounds the difference in continuation costs. Here $Z,e,A_r$ are all computed on the path \emph{before insertion}.

\section{Quadratic error bounds and implementation within the memory budget}\label{mr:late}
\subsection{Intervals near the horizon}
The history used by the ideal rule satisfies \eqref{mr:surrogate}. Thus in stratum $j$ its acceptance threshold also lies within $2/s\pm\poly(j)s^{-\alpha}$. The survival argument of Section~\ref{mr:envelope} with $r=1$ applies, so the rule stops almost surely. Apply the Mecke formula for Poisson processes to \eqref{mr:perfdiff}, grouping terms by $j\le Z<j+1$ and by dyadic intervals $r/2<s=1-t\le r,\ r=2^{-a}$, $a=0,1,\ldots$.

Suppose $r\le r_j=1/\poly(j)$, taking the polynomial large enough that $r_j\le1/4$ and Lemma~\ref{mr:deriv} applies at every time in the interval. The bounds on the two thresholds allow disagreements only for
\begin{equation}\label{mr:band}
 1/r\le y\le 6/r .
\end{equation}
An active disagreement in this interval requires survival to remaining time $r$. By \eqref{mr:void}, in stratum $j$ this requires a void in a deterministic region, an event of probability at most $\poly(j)r^2$. The region satisfies the condition preceding \eqref{mr:weighted}.

Fix the original path and a probe height $y$. Let $J_0$ count the new points below $y$ in this interval. The rectangle in question has area at most 3. Between these points $N_{h_t}(y)$ is constant, and adding higher points cannot lower the continuation value. For $t<t'$ in the same gap put $s'=1-t'$, so $t'-t\le r/2\le s'$. First hold the earlier history fixed and then add the intervening high points. Lemma~\ref{mr:deriv} gives
\[
 D(1-t',h_{t'},y)-D(1-t,h_t,y)\ge c(t'-t)/r^2.
\]
Thus the total length of the set of probe times satisfying \eqref{mr:margin} in this interval is at most
$C(1+J_0)r^2 E_j(y,r)$. Multiplying by the bound $E_j(y,r)$ on the rank gap at each disagreement gives a squared error. The argument allows upward jumps of the continuation value.

First multiply by the void probability, then apply the conditional bounds \eqref{mr:weighted} and \eqref{mr:weighted3} to the remaining process. Since $G_H(y)\le C B_r$ on \eqref{mr:band}, the expected loss in this stratum and interval is at most
\begin{align}
 \poly(j)r^2\int_{1/r}^{6/r}
 r^2\E_0[\ind_{\{Z\ge j\}}(1+J_0) E_j(y,r)^2]\dd y
 \le \poly(j)\ee^{-cj}r^3 B_r^2.\label{mr:shell}
\end{align}
Each prospective insertion uses the ideal path only up to the insertion time, so the same necessary condition for survival to the start of the interval applies throughout. Summation over $j$ costs only a constant factor. In summing over dyadic $r$, use
\[
 r^3 B_r^2=H^{-3}
 \begin{cases}(rH)^{-1},&rH\ge1,\\ (rH)^{1/2},&rH<1.\end{cases}
\]
Both geometric series converge.

\subsection{The remaining intervals}
For fixed $j$, when $r>r_j$ we have $s^{-1}\le \poly(j)$, and all heights at which a disagreement is possible are bounded by $\poly(j)$. In the region $e(y)=0$, the right side of \eqref{mr:margin} is at most $\poly(j) A_r$. At any fixed time, since $D$ decreases in $y$ at rate at least $s$, the total length of the set of such heights permitting disagreement is at most $\poly(j)A_r$. Hence the integral of the rank gap over these heights is at most $\poly(j) A_r^2$. On the region $e(y)>0$ we have $e(y)\ge1$, so $C(e(y)^2+\poly(j)A_r^2)$ bounds the rank gap. Both estimates can dispense with the survival condition.
Use $B_r\le(rH)^{-2}\le\poly(j)H^{-2}$ and, for $y\le\poly(j)$, the bound $G_H(y)^2\le\poly(j)H^{-5}$ (if $y\ge H$ use $H\le\poly(j)$). The expected contribution at each time is at most $\poly(j)\ee^{-cj}H^{-4}$. The intervals have total length at most one. Together with \eqref{mr:shell}, this bounds the regret of the ideal rule by $C H^{-3}$.

\subsection{Deterministic cutoff and actual states}
From remaining time $s_0=H^{-3}$ onward, switch for every history to the simple rule taking the first point below $2/s$. Given the history at the switch, the calculation in \eqref{mr:Vupper} bounds the mean rank under this rule by $C(1+Z)/s_0$. Applying the same void argument as in \eqref{mr:surv} to the ideal rule gives the weighted survival bound $\E[(1+Z)\ind_{\mathcal A(s_0)}]\le C s_0^2$. Hence the change costs at most $Cs_0$. Here we first bound the conditional expectation by means of the count error in the history before the cutoff, then enlarge this bound using $Z$ for the entire path.

If an update would give $J>C_1H$, select the low point triggering that update. This event has exponentially small probability. The rank is at most $1+N_1(M)$, whose second moment is at most $C(1+M)^2$, so the cost is negligible. Before the cutoff the state consists solely of the count vector. When $J\le C_1H$, the inequality $\log(1+1/d_I)\ge 1/(1+d_I)$ bounds the number of recorded points by $C H(1+M)$. Thus the total count function of the surrogate history is bounded by $C H(1+M)+x$. The simple rule gives a continuation value of at most $C H(1+M)+4+2/s$. The immediate cost is at least $sy$. Hence for $s\ge H^{-3}$ all arrivals above $A=H^{10}$ may be ignored (for sufficiently large $H$). It follows also that we need only inspect locally finite windows.

Of the powers of two no larger than $c_0\ell(m)$, take the largest as $H$. Choosing $c_0$ sufficiently small ensures $\exp(C_1H)\le m$ for all sufficiently large $m$. This gives the upper bound under the running state constraint.

\subsection{Two raw slots}
Following the encoding method of Rubtsov \cite[Section~7]{rub}, take $H$ to be the largest power of two not exceeding $c_0\ell(B)$, with $A<B/2$ and the number of distinct vectors $m_H\le\sqrt B$. Partition $(A,B]$ into $m_H$ equal intervals, each representing a count vector. The first slot holds a past observation in the corresponding interval, with the initial empty slot representing the zero vector. While the second slot is empty, make decisions as usual. Upon rejecting a low point that must be recorded, place it in the second slot. The two slots together determine the new vector. At the first high arrival in the interval for that vector, overwrite the first slot with this arrival and clear the second. If another arrival $y\le A$ occurs while waiting, select it immediately. At the cutoff switch directly to the simple rule above.

In any one wait the probability of such a conflict is at most $A/(A+(B-A)/m_H)$, and the expected number of waits is at most $A$. The overall conflict probability is therefore at most $2A^2/\sqrt B$. In a conflict the rank is at most $1+N_1(A)$. The second moment bound shows that the increase in expected cost is at most $C(1+A)A B^{-1/4}=o(H^{-3})$. This proves both Poisson upper bounds. Small parameter values are covered by the simple rule upon increasing the constants.

\section{Early observations for the lower bound}\label{mr:bits}
We now require only that $H$ be a sufficiently large integer. We construct an event of probability at least $cH^{-2}$ on which stopping too early costs at least one rank and the observations before compression encode on the order of $H$ independent bits. A later random arrival will probe one of these bits. This probe is an ordinary arrival and the rule receives no additional signal.

\subsection{Making early stopping costly}
Set $b_0=4$, $a_0=1/2$ and $t_0=1-b_0/H$. For $0\le t\le t_0$ exclude all points below the curve
\begin{equation}\label{mr:wall}
 U(s)=2/s+D_0 s^{-\alpha},\qquad s=1-t .
\end{equation}
Here $D_0$ is large and independent of $H$. Denote this event by $E_0$. Its probability is
\[
 \exp\left(-2\log(H/b_0)-D_0\frac{1-(b_0/H)^{1-\alpha}}{1-\alpha}\right)
 \ge c(D_0)H^{-2}.
\]
Given $E_0$, the conditional mean of the past count is
\[
 m_t(x)=t x-\int_{1-t}^1\min(x,U(v))\dd v .
\]
Apply the concentration bound of Section~\ref{mr:envelope} about this conditional mean. We can first choose a fixed $Z_0$ independently of $D_0$ such that, except on an event of conditional probability less than $1/20$,
$|N_t(x)-m_t(x)|\le Z_0(1+x^\alpha)$ simultaneously for all $t\le t_0,x\ge0$. The argument below also works with $Z_0$ increased by 3. For fixed $D_0$ the total area removed below height $x$ is at most $C(D_0)(1+\log(1+x))$. Thus \eqref{mr:hist} holds as well, with $b=t$ and a fixed constant $z$.

For any $y\ge U(s)$ the cost of stopping immediately is at least
\[
 1+y-2\log(1/s)-D_0(1-s^{1-\alpha})/(1-\alpha)
 -(Z_0+3)(1+y^\alpha).
\]
The simple rule bounds the continuation cost by $4+2t/s+(Z_0+3)(1+(2/s)^\alpha)$, since only an upper bound on past counts is needed. The preceding lower bound increases with $y\ge U(s)$ provided $D_0$ is sufficiently large. Also,
\[
 \frac{1-s^{1-\alpha}}{1-\alpha}\le c_\alpha s^{-\alpha},
 \qquad c_\alpha=\alpha^{\alpha/(1-\alpha)}<1 .
\]
This follows by maximizing $s^\alpha-s$. At $y=U(s)$ we have $U(s)^\alpha\le (2+D_0)^\alpha s^{-\alpha}$, and $\log(1/s)\le C s^{-\alpha}$. Thus, fixing $Z_0$ first and then taking $D_0$ sufficiently large, stopping immediately costs at least 1 more than continuing, uniformly over $0<s\le1$.

\subsection{Hiding independent left and right positions}
Divide $[H,2H)$ into $H$ unit cells and denote the center of cell $i$ by $x_i$. Fix $0<\eta<10^{-3}$ and take the following intervals around each center.
\[
 I_i^-=[x_i-3\eta,x_i-2\eta],\qquad
 I_i^+=[x_i+2\eta,x_i+3\eta],\qquad
 J_i=[x_i-\eta,x_i+\eta].
\]
For sufficiently large $H$ we have $U(b_0/H)<H$, so the Poisson process in these cells during $[0,t_0]$ is unaffected by $E_0$. Call a cell usable if by $t_0$ it contains exactly one point, with arrival time in $[1/16,1/8]$ and height in $I_i^-\cup I_i^+$. The cells are usable independently with probability $(2\eta/16)\exp(-t_0)$. By a binomial tail bound, with conditional probability at least $1-\exp(-cH)$ the number of usable cells satisfies $d\ge c_2H$.

Reveal each usable point's arrival time and relative position within its subinterval, leaving only the choice of left or right unknown. Write $\xi_i=1$ for a left position. Give the decoder all other early data and the independent seed as well. Conditional on this information, the $d$ bits $\xi_i$ remain independent and fair. To keep the good count event from revealing any of them, first move each usable point to its cell center when checking this event. At each time and height the count changes by at most 1, since only the cell containing that height can matter. Require the new count to differ from $m_t(x)$ by at most $(Z_0+1)(1+x^\alpha)$. This condition is determined by the revealed information, fails with conditional probability less than $1/20$, and ensures the relaxed bound above for every possible assignment of left and right positions.

Write $\bar h$ for the history up to $t_0$ with the usable points moved to their centers. We may also require that at most $C(1+B')$ early points lie below a given ceiling $B'$, with conditional failure probability less than $1/20$. Indeed, take the largest possible count over the positions before and after moving the points. This exceeds the true count by at most 1, so Markov's inequality suffices. Conditional on $E_0$, the joint event still has probability bounded below by a positive constant and is independent of the hidden bits.

\section{A lower bound from a single later probe}\label{mr:probe}
\subsection{A sufficiently long time window for each usable cell}
Given the early data of the preceding section, put $n_i=N_{\bar h}(x_i)$, excluding the point at the cell center. For $a_0/H\le s\le b_0/H$ define
\[
 g_i(s)=F(s,\bar h+\delta_{x_i})-1-n_i-sx_i .
\]
We always use the future value in the original model. The decision maker is unaware of the restrictions on later arrivals imposed below. By \eqref{mr:hist} and \eqref{mr:V}, uniformly,
\[
 g_i(s)=2t_0/s-t_0x_i+O(H^\alpha).
\]
Hence the function is negative at $s=b_0/H$ and exceeds 1 at $s=a_0/H$. By Lemma~\ref{mr:deriv} it is strictly decreasing in $s$ on this interval with Lipschitz constant $CH^2$, so the absolute difference is at most $CH^2$ times the difference in durations. For longer intervals we sum over subdivisions. Thus
\[
 W_i=\{s:7/16\le g_i(s)\le9/16\}
 \quad\text{has length at least } c_3 H^{-2}.
\]
The revealed information alone determines each time window.

During $t_0<t\le1-a_0/H$ consider the region below height $L H$, where $L>10$ is a large constant to be fixed later. Require that this region contain just one point, with $s=1-t\in W_i,\ y\in J_i$. These events are mutually exclusive for distinct $i$. Given the early data, the probability for each $i$ is
\begin{equation}\label{mr:probeprob}
 \ee^{-L(b_0-a_0)} |W_i|\cdot 2\eta\ \ge\ c_4 H^{-2}.
\end{equation}
The process at heights at least $LH$ remains independent. Denote the history of these high points before the probe by $h^{\rm hi}$.

\subsection{Controlling the unrestricted high points}
In the absence of high points, the sum of distances between corresponding positions in the true early history and $\bar h$ is at most $3\eta H$. Moving the probe itself adds at most $\eta$. By the displacement estimate of Section~\ref{mr:policy}, the change in continuation value is at most $s(3\eta H+\eta)$. Apart from $\xi_i$, the immediate stopping cost changes by only $s|y-x_i|\le s\eta$, since there is no other old point in this cell. The combined error is less than $1/16$.

The increment in continuation value due to high points is nonnegative. Fix the probe time and height. After adding the high points, apply the optimal rule for the centered history, letting it ignore these additional past points. Conditional on the centered history, integration against the intensity of the high points and Lemma~\ref{mr:density} give
\begin{align*}
 \E_{\rm hi}\{F(s,\bar h+\delta_{x_i}+h^{\rm hi})-
                   F(s,\bar h+\delta_{x_i})\}
 &\le \frac{b_0}{H}\E(Y_*-LH)_+\\
 &\le \frac{C}{H s^2 L H}\le C'/L .
\end{align*}
The constants depend only on the count bounds already fixed. We can add the high points to the centered history first and then move the old points, since the displacement estimate above still applies. Choose $L$ large enough that the probability of an increment exceeding $1/16$ is less than $1/8$. This bound holds for each fixed probe and need not hold simultaneously for all probes.

We must also ensure a fixed loss for choosing a high point before the probe. By the concentration bound of Section~\ref{mr:envelope}, except on an event of conditional probability less than $1/8$, the total number of high points in the later period below any height $x$ is at most $(b_0/H)x+C(1+x^\alpha)$. For such histories, \eqref{mr:Vupper} bounds the continuation cost at a high arrival by $2H/a_0+O(H^\alpha)$, since the slope $t_0$ of the true early history plus the slope of the later upper bound is at most 1. The immediate cost is at least the number of early points in $[0,LH)$, which is $t_0LH-O((LH)^\alpha)$. Fix $L$ and then take $H$ sufficiently large to make the gap exceed 1.

Thus for each fixed probe, with conditional probability at least $3/4$ over the high points, two properties hold simultaneously for every assignment of the hidden bits. First, any choice before the probe loses at least 1. Second, at the probe the absolute difference between \eqref{mr:gap} and $g_i(s)-\xi_i$ is at most $1/8$. The optimal action is therefore to stop when $\xi_i=0$ and to continue when $\xi_i=1$. The conditional cost of an error is at least $1/4$. Neither condition on the high points uses the hidden bits.

\subsection{Finite states cannot answer all probes correctly}
For any fixed early data, suppose that at compression there are at most $M_0$ states including the symbol for having stopped. Give the decoder these data. Starting from a state, simulate any specified future. If the rule has not stopped before the probe, the decoder uses its action there to predict $\xi_i$. If it has already stopped, guess arbitrarily. An incorrect guess implies an error monitored by \eqref{mr:lowerperf}. Monitor up to $1-a_0/H$, recording all actual stops and only those rejections at heights at most $2H$.

Given the state and the public early data, let $p_i$ be the minimum posterior probability of error in guessing bit $i$, namely the smaller of the two conditional probabilities of left and right. Given the public data, the probe time, height and later process are independent of the hidden bits and the state. Hence the error probability is at least $p_i$ for each good probe. If
\begin{equation}\label{mr:capacity}
 \log M_0\le c_5 d,\qquad c_5<\log 2-h(1/4),\qquad
 h(v)=-v\log v-(1-v)\log(1-v),
\end{equation}
then averaging over states gives $\sum_i\E p_i\ge d/8$ for sufficiently large $d$. Indeed, the coordinatewise majority predictions for the states give at most $M_0$ binary strings of length $d$. The neighborhood of any string consisting of strings differing in at most $d/4$ positions contains at most $\exp(dh(1/4))$ strings, by weighting the terms of the binomial theorem. A uniform string lies in the union of these neighborhoods with probability at most $1/2$. Outside the union there are at least $d/4$ errors. We average separately for each realization of the public early data.

Summing \eqref{mr:probeprob} over $i$ and using the probability of a good high-point configuration, \eqref{mr:lowerperf} and the early event of Section~\ref{mr:bits}, we obtain
\begin{equation}\label{mr:lb}
 \E R_\pi -V \ge c H^{-2}\cdot H^{-2}\cdot d \ \ge c' H^{-3}.
\end{equation}
For a single compression, $M_0\le m+1$. Taking $H$ to be a sufficiently large fixed multiple of $\ell(m)$ rounded up ensures \eqref{mr:capacity}. All points after time $1/4$ and before $t_0$ have already been revealed and supply no new hidden bits.

For the raw-slot model, take $B'=B$. Given the public data, each point eligible for storage has at most two possible positions and a known arrival time. Each remaining point has one possible position. Each raw slot therefore has at most $C(1+B)$ possible states including the empty state. Thus
$M_0\le1+l[C(1+B)]^k$. It suffices to take $H$ to be a sufficiently large multiple, depending on $k,l$, of $\ell(B)$. This proves both Poisson lower bounds. For small fixed parameters use the same construction with a sufficiently large fixed $H$.

\section{Transfer between the Poisson and fixed-sample models}\label{mr:discrete}
We give explicit transfer errors because convergence for a fixed budget need not be uniform for growing budgets. We use two elementary estimates. Both on the full strip and for $n$ independent uniforms on $[0,n]$, throughout the range of heights we have
\begin{equation}\label{mr:height}
 N_1(x)\ge x/2-K,\qquad \E K\le C.
\end{equation}
Apply Markov's inequality at each integer $j$ to $\exp(-N_1(j))$, whose expectation is at most $\exp(-(1-\ee^{-1})j)$. Sum over $j$ and fill the gaps between integers by monotonicity. Thus a rule with bounded expected rank also has bounded expected selected height. The second estimate is that a Poisson variable of mean $n+O(n^{3/4})$ deviates from its mean by more than $n^{3/4}/4$ with probability at most $C\exp(-c\sqrt n)$, directly by exponential moments.

\subsection{Embedding a discrete rule in the Poisson strip}
Take $\lambda=n+n^{3/4}$. Read the points with $y\le\lambda$ in chronological order, multiply their heights by $n/\lambda$ and feed them to the discrete rule. If no selection has been made by $t_*=1-n^{-1/4}/4$, use the simple rule on the remaining suffix. Let $K_\lambda$ be the total number of points in $[0,1)\times[0,\lambda]$. Extend the time process independently so that the first $n$ marks always exist. These marks are independent uniforms, independent of the arrival times.

If at least $n$ points have arrived by $t_*$, the simulation must have made its choice by then. The rank among the first $n$ marks equals the discrete rank. Given the number of arrivals and the chosen discrete height $Y$, the expected number of additional marks below the selection is $(K_\lambda-n)Y/n$. Points above $\lambda$ do not contribute to the rank. If the original rule has expected rank at most 5, then \eqref{mr:height} and independence bound the additional expectation by $C n^{-1/4}$. The probability that fewer than $n$ points have arrived by $t_*$ is at most $C\exp(-c\sqrt n)$. On this event, if a selection has already been made its rank is at most $K_\lambda$. If we switch to the simple rule, its conditional expected cost given the prefix is at most $3+C n^{1/4}$ plus the intercept of a linear count bound, with uniformly bounded second moment. The latter follows from the reverse analogue of \eqref{mr:height}, namely $N_t(x)\le 2x+K'$, by summing positive exponential moment bounds. The Cauchy--Schwarz inequality shows that this event has negligible cost. Thus
\begin{equation}\label{mr:poisson-lift}
 \E R_{\text{simulation}}\le \E R_{\text{discrete}}+C n^{-1/4}.
\end{equation}

The unrestricted discrete value satisfies $V_n\le V$. Divide the strip into $n$ equal time cells. Their minimum heights are independent and identically distributed, so applying their distribution function gives independent uniforms. Given each minimum, we can generate the other conditional Poisson points and the times in that cell. The discrete rule simulates the strip choice and takes the minimum of the cell containing the selected point. Its rank among cell minima is at most the strip rank. Thus applying \eqref{mr:poisson-lift} to a nearly optimal discrete rule also gives
\begin{equation}\label{mr:finite-values}
 0\le V-V_n\le C n^{-1/4}.
\end{equation}

\subsection{The cut for the discrete lower bound}
We cannot assume that the simulated rule has only $m$ states at the deterministic time $1/4$, since the arrival index indicated by the clock is then random. Instead read the state immediately after processing mark number $\lfloor n/4\rfloor$. In the construction of Sections~\ref{mr:bits} and~\ref{mr:probe} require this arrival to occur in $[1/8,1/2]$. Under the original Poisson law the failure probability is at most $C\exp(-cn)$. Provided $\lambda>2H$, both possible hidden heights lie in the band, so the public early data determine both this event and the arrival date. All hidden bits precede the cut, and all other marks from the cut up to $t_0$ are already revealed. Also require $1-a_0/H<t_*$ so that the simulation does not switch to the suffix before probing ends. Given the public data, the entire decoding argument now applies unchanged.

In the raw-slot model write $B_n=\min(B,n)$ for the effective ceiling. Marks eligible for storage have height at most $B'=\lambda B_n/n\le2B_n$. Given the public data one can list the original indices, the two possible raw values and the dates. The state count is still bounded by $1+l[C(1+B_n)]^k$. The simulator can compute the index after the cut from the known starting index and subsequent arrivals, without any extra information at the cut. Hence both lower bounds take the form
\[
 \E R_{\text{discrete}}-V_n\ \ge\ cH^{-3}-C n^{-1/4}.
\]
Here we used $V_n\le V$. Original rules with cost above 5 satisfy the conclusion immediately. When $H=O(n^{1/16})$, taking $n$ large enough ensures all the hypotheses and makes the error $o(H^{-3})$. In the raw-slot model $\ell(B_n)=O(\log n)$, so the result is uniform in the ceiling.

\subsection{Running the upper-bound rule on a fixed number of uniforms}
In the other direction take $\lambda=n-n^{3/4}$. Use the read-only seed to generate a Poisson time process of rate $\lambda$. At time number $i$ take discrete input number $i$ multiplied by $\lambda/n$ as the mark. The discrete clock gives $i$, so the previous date need not be stored separately. For the analysis, add independent higher points and infinitely many subsequent marks. Before the cutoff the upper-bound rule needs only the points in $[0,A]$ and the coding interval for raw slots. Take $A=H^{10}<\lambda$ and use the strip ceiling $B_n/2$ in the raw-slot model. Its coding interval also lies below $\lambda$, and the actual inputs after inverse scaling do not exceed $B_n$. Classification and updates use the raw values directly.

Switch to the simple rule when the remaining duration reaches $s_0=H^{-3}$. While it is at least $2/\lambda$, every point eligible for selection lies in the band. If the rule has still not stopped by then, the discrete rule may switch to taking the last input with certainty. The probability of reaching this time is at most $(2/(\lambda s_0))^2$ by the survival bound for the suffix alone. We may also force selection of the last input if $K_\lambda$ exceeds $n$ or we reach the last input without a selection. Suppose that
$|K_\lambda-\lambda|\le n^{3/4}/4$ and the strip choice occurs before the remaining time falls to $2/\lambda$, i.e., before calendar time $1-2/\lambda$. Then the strip and discrete rules select the same mark. The remaining events cost at most
\[
 C n\exp(-c\sqrt n)+C H^6/n .
\]
In implementation, process earlier inputs as usual. If the seed assigns the next input a time past the effective deadline, ignore inputs until the last one and take it compulsorily. The clock and the fixed seed determine this condition.

When the choices coincide, the rank among the first $K_\lambda$ inputs is at most the strip rank. The remaining independent inputs contribute an additional conditional expectation of $(n-K_\lambda)Y_*/\lambda$, where $Y_*$ is the height selected on the strip. Condition first on the schedule and all points before time 1, then integrate over later marks. By \eqref{mr:height} the additional expectation is at most $C n^{-1/4}$. By \eqref{mr:finite-values} the discrete upper bound is
\[
 C H^{-3}+C n^{-1/4}+C H^6/n.
\]
When $H=O(n^{1/16})$, both additional terms are $o(H^{-3})$. For small fixed budgets the simple memoryless rule suffices. For instance, with $j$ inputs remaining including the current one, take the first input below $2n/(j+1)$. Its expected rank is bounded by an absolute constant. This completes the proof of Theorem~\ref{mr:theorem}.\hfill$\square$

\section{Allowing the number of labels to vary}\label{mr:labels}
We now treat the labels themselves as an information resource. Write $L(B,l)=\ell(B)+\log l$. First, for each fixed $k\ge2$, we can strengthen \eqref{mr:r2} to
\begin{equation}\label{mr:multi}
 \Reg_{\slot}(B;k,l)\asymp_k L(B,l)^{-3}.
\end{equation}
Indeed, the lower bound uses $1+l[C(1+B)]^k$ states, so it suffices to take $H\asymp_k L(B,l)$. For the upper bound use the better of the two-slot scheme and the running finite-state scheme using only $l$ labels. Together they give the same order. With just one raw slot, the way a value can be written imposes a further constraint.

\begin{theorem}[One raw slot]\label{mr:single}
For $l\ge1$ and $B\ge0$, with absolute comparison constants,
\begin{equation}\label{mr:one}
 \Reg_{\slot}(B;1,l)\asymp
   \max\{l^{-1},\,L(B,l)^{-3}\}.
\end{equation}
Without a storage ceiling the optimal Poisson regret is of order $1/l$. The discrete versions of \eqref{mr:multi} and \eqref{mr:one}, with $\min(B,n)$ in place of $B$, hold uniformly for $n\ge C_0\ell(l)^{16}$ and sufficiently large $n$. In the absence of a ceiling the effective discrete ceiling is $n$.
\end{theorem}

\subsection{A lower bound from the one-slot write constraint}
The total state count already yields the lower bound $L(B,l)^{-3}$. The additional $1/l$ bound follows from the argument with two successive probes in Sections~4--5 of Rubtsov~\cite{rub}. We give the details within our construction to show that the constants are uniform in $l$.

In the construction of Section~\ref{mr:bits} choose a sufficiently large \emph{fixed} $H$ and specify two distinct cells. Require exactly one point in each cell during $[0,t_0]$, with height $X_i$ uniform on the whole interval $[x_i-\eta,x_i+\eta]$ about its center and arrival time in $[1/16,1/8]$. Specifically, require the times and positions to lie in these intervals and then condition on the times and the background outside the cells. The conditioning event has fixed positive probability. Reveal all other cells. The two early heights are independent uniforms in their respective intervals. Denote the earlier one by $X_1$. To ensure the count conditions, first apply concentration outside the two specified cells and then add the two points. Removing two unit cells changes any count mean by at most 2. Hence increase the fixed $Z_0$ of Section~\ref{mr:bits} by a constant before choosing $D_0,L,H$. Good backgrounds still have probability bounded below by a positive constant.

Let the probe height range over one of these two intervals, with time in the corresponding $W_i$. The earlier estimates for continuation value, displacement and premature stopping are unchanged. The optimal decision is to stop for $y<X_i$ and continue for $y>X_i$, with a gap of at least $1/4$. The independent high-point background is good with probability at least $3/4$. The condition for this depends on the centered history and is independent of $X_1,X_2$.

Fix all public data. Immediately after the second point has been processed, provided the rule has not stopped, the sole register either retains old contents depending only on $X_1$, stores $X_2$, or is empty. There are also $l$ labels. Both points may determine which branch is taken, but the contents on each branch depend on at most one of the two heights. Including the stopped symbol gives at most $3l+1$ such branches. To estimate $X_i$ from a state, fix $y$ and average over times in $W_i$ and good high-point backgrounds to obtain the probability $p_i(y)$ that the simulated rule predicts stopping. If it has already stopped, predict arbitrarily. Put
\[
 \widehat X_i=x_i-\eta+\int_{x_i-\eta}^{x_i+\eta}p_i(y)\dd y .
\]
Then $|\widehat X_i-X_i|$ is at most the integral of the mean prediction error probability over this interval, since the true acceptance indicator integrates to $X_i-(x_i-\eta)$. The two probes correspond to mutually exclusive events. Integrating according to \eqref{mr:probeprob} and using \eqref{mr:lowerperf} gives regret at least $c\E\sum_i|\widehat X_i-X_i|$, where $c>0$ may depend on the previously fixed $H$ but is independent of $l$.

On each branch the estimators lack access to at least one target height. Under the uniform law on the whole rectangle, the probability that both estimates are accurate to within $\delta$ is at most $\delta/\eta$, by integration over the unknown coordinate. Take a union over all branches before restricting to the selected branch. With $\delta=\eta/(2(3l+1))$, the probability that an error exceeds $\delta$ is at least $1/2$. This gives a lower bound $c/l$ with no restriction on the highest storable value.

\subsection{Holding low points temporarily in labels}
If $\log l\ge\ell(B)$, the running rule with $l$ states suffices. Otherwise take $H$ to be the largest power of two at most $c_0\min\{\ell(B),l^{1/3}\}$. We show how to achieve regret $O(H^{-3})$ with $O(H^3)$ labels and one raw slot. For small fixed $H$ the simple rule still suffices. Replace only the low part of \eqref{mr:grid} by
\[
 d_H^{\,\prime}(x)=\max\{((1+x)/H)^5,\ (1+x)^2/H^3\}\qquad(0\le x<H).
\]
There are at most $C H^3$ cells. For the low part it suffices to integrate $H^3/(1+x)^2$, and the high part has at most $CH$ cells. The cost in \eqref{mr:mgf} remains $O(H)$ because the upper bound on cost per unit length in the low part is nonincreasing in cell width, up to constant factors. In the analysis of the ideal rule augment $G_H$ by $(1+x)H^{-3/2}$ in the low part. The right side of \eqref{mr:weighted2} needs only an additional $C/(rH^{3/2})$, since $\int_0^\infty W_r(x)(1+x)\dd x\le C/r$. In \eqref{mr:band} the same additional bound applies to the new $G_H$. Thus summing \eqref{mr:shell} over dyadic time intervals incurs only the additional cost
\[
 C\sum_{r=1,1/2,\ldots}r^3/(r^2H^3)=O(H^{-3}).
\]
On the remaining intervals we have $s^{-1}\le\poly(j)$ and $y\le\poly(j)$, so the coarse bound of Section~\ref{mr:late} incurs an additional $\poly(j)\ee^{-cj}H^{-3}$, also summable.

The first slot still represents an entire previous count vector. Replace the second slot by a label indicating either that it is idle or the cell of the low point just rejected and awaiting storage. Choosing $c_0$ sufficiently small ensures that at most $l$ labels are needed. There is no need to store the exact height of this point. If two updates conflict, again select the second point immediately. The same calculation as before bounds the probability and cost. This proves the upper bound in \eqref{mr:one}. In the Poisson model without a ceiling we may use any sufficiently large finite ceiling to implement this scheme.

For the discrete capacity lower bound and the upper bound again use Section~\ref{mr:discrete}. Subtracting $O(n^{-1/4})$ from the $1/l$ term need not preserve its order in general. We need this lower bound only when $l\le L(\min(B,n),l)^3$. The sample size assumption guarantees $L(\min(B,n),l)=O(n^{1/16})$, hence $n^{-1/4}=o(1/l)$ in this case. The actual input corresponding to the second point lies in the band and its arrival index is determined by the public data. The one-slot branch argument still applies, proving the discrete lower bound.\hfill$\square$

\section{Retaining only the lowest observations}\label{mr:lowest}
A rule free to store past raw values can transmit information through the intervals containing them. Another common approach simply retains the lowest values. We compare these forms of memory. Let $\Reg_{\min}(k;l)$ denote the optimal regret under a memory restriction at a single cut. At time $1/4$, apart from a choice among a fixed number $l$ of labels, only the $k$ lowest values seen so far and their dates are available. They are sorted by value, so their storage order cannot convey further information. Information is unrestricted at other times. Write $\Reg_{\min}^{\rm all}(k;l)$ for the optimal regret when this restriction holds throughout. In the discrete model the cut follows $\lfloor n/4\rfloor$ inputs. If fewer than $k$ inputs have been seen, all are provided.
\begin{theorem}[Number of lowest observations retained]\label{mr:lowest-thm}
For fixed $l\ge1$ and integer $k\ge1$,
\begin{equation}\label{mr:lowest-result}
 c_l k^{-2}\le\Reg_{\min}(k;l)\le
 \Reg_{\min}^{\rm all}(k;l)\le C k^{-2}.
\end{equation}
The upper bound uses neither labels nor dates. For fixed $l$ the same order holds in the discrete model when $n\ge C_l(1+k)^{10}$ and $n$ is sufficiently large.
\end{theorem}

\subsection{Upper bound}
Put $M=k/16$. In the ideal rule first retain the exact history below $M$ and as before replace higher points by $M+i/t$. Take $k$ sufficiently large for now. The count error $e(x)$ vanishes for $x<M$. For $x\ge M$ it is again bounded by the interval count fluctuation used at the end of Section~\ref{mr:code} plus 1. The slope and fluctuations of the surrogate history still satisfy \eqref{mr:surrogate}. In the second moment argument of Section~\ref{mr:risk} use
\[
 G(x)=\ind_{\{x\ge M\}}\sqrt{x},\qquad
 B_r^*=\min\{r^{-2}M^{-3/2},\,r^{-1/2}\}
\]
in place of $G_H,B_r$. The former follows from the same eighth moment estimate. The latter bounds, up to an absolute constant, the integral of $W_r(x)\sqrt{x}$ from $M$ to infinity. In \eqref{mr:band} we also have $G(y)\le C B_r^*$, since a nonzero value requires $rM\le6$. Thus the cost near the endpoint is bounded by
\[
 C\sum_{r=1,1/2,\ldots}\min(r^{-1}M^{-3},r^2)\le C'M^{-2}
\]
On the remaining intervals $r^{-1},y\le\poly(j)$ and $(B_r^*)^2\le\poly(j)M^{-3}$. Whenever $G(y)$ is nonzero we have $M\le\poly(j)$, hence also $G(y)^2\le\poly(j)M^{-3}$. The early cost is at most $CM^{-3}$.

Switch to the simple rule at remaining duration $M^{-2}$, at cost at most $CM^{-2}$. If point number $k+1$ below $M$ arrives before the cutoff, select it. Its rank is at most $1+N_1(M)$. The count over the entire period is Poisson with mean $k/16$ and has exponentially small probability of exceeding $k$. Thus this change adds negligible expected rank. The lowest $k$ values always determine the low points needed. Once $k$ values are below $M$, the next low point is selected immediately without further information. For the discrete transfer, before the cutoff it suffices to inspect heights up to $M^6$ for sufficiently large $M$. The reasoning is as in Section~\ref{mr:late} with the bound on the number of records replaced by $k$.

\subsection{Hidden information for the lower bound}
Now take $H$ to be a sufficiently large fixed multiple of $k$, at least $32k$, adding a fixed constant if needed. Use the early empty region of Section~\ref{mr:bits}, again with $t_0=1-4/H$. In $[H,2H)$ choose two height intervals of equal length
\[
 I^-=[H,H+\eta H],\qquad I^+=[H+2\eta H,H+3\eta H],
\]
where $0<\eta<1/100$ will be chosen small depending only on $l$. Set aside all points during $[1/16,1/8]$ in these two intervals. Reveal their times and relative positions within the intervals, hiding only which interval contains each point. Given these data, all remaining points up to $t_0$ and the seed, the left and right choices remain independent fair bits. Their total number $d$ is Poisson with mean $\eta H/8$. Require
\begin{equation}\label{mr:low-d}
 \eta H/16\le d\le\eta H/4.
\end{equation}
This condition holds with high probability given the early empty region. Also require that at least $k$ points below $H$ arrive before time $3/16$. This involves only the public background. Since the excluded heights in this time interval are bounded by a fixed constant, the conditional probability of this event also tends to 1. Thus the $k$ lowest values and their dates at the cut are unaffected by the hidden bits.

For the early background with the hidden points removed, require the count fluctuations about their conditional means to be bounded by $Z_0(1+x^\alpha)$. By Section~\ref{mr:envelope} the probability that these conditions hold jointly, given the early empty region, has a fixed positive lower bound. Restoring the hidden points in any left and right positions gives an error relative to $m_t(x)$ of Section~\ref{mr:bits} of at most
\begin{equation}\label{mr:low-uniform}
 Z_0(1+x^\alpha)+\ind_{\{x\ge H\}}\eta H.
\end{equation}
This bound lets us rule out premature stopping for all possible positions, with the following refinement of the empty region. For $y<H$ the lower bound on immediate cost is unchanged, but continuing with the simple rule incurs an extra error from past points. The crude bound $\eta H$ would be too large. This term is at most
\[
 \eta H\,\Pp(Y_{\text{simple}}\ge H)\le \eta H\min\{1,4/(sH)^2\},
\]
since the simple rule must then select within the last $2/H$ units of time. Even with $s\ge4/H$ this term can grow with $H$. We absorb it by refining the early empty region.
Specifically, replace \eqref{mr:wall} by
\[
 U_H(s)=2/s+D_0s^{-\alpha}+10\eta/(Hs^2)\quad (4/H\le s\le1),
\]
and use this excluded region and the corresponding mean $m_t(x)$ from the start of this section. The additional area is at most $10\eta/4$, so the early event still has probability at least $cH^{-2}$. At $s=4/H$ we still have $U_H(s)<H$, leaving the hidden points' distribution unchanged. For $U_H(s)\le y<H$ the additional lower bound $10\eta/(Hs^2)$ on height covers the extra expectation $4\eta/(Hs^2)$ under the simple rule. The excluded area increases by only a constant, and $U_H(s)\le(2+D_0+10\eta/4)/s$, so the argument for choosing $D_0$ in Section~\ref{mr:bits} remains valid. For $y\ge H$, by \eqref{mr:low-uniform} and the monotone lower bound $y-Z_0 y^\alpha$, the immediate cost is at least $(1-\eta)H-O(H^\alpha+\log H)$. The continuation cost is at most $H/2+\eta H+O(H^\alpha)$. Thus in both cases an erroneous stop costs more than 1.

\subsection{Probing fluctuations of a binomial count}
Write $\xi$ for the vector of $d$ bits and $U$ for the number of points on the left. Given the public data, $U\sim\operatorname{Bin}(d,1/2)$. Let the probe height $y$ range over
$J=(H+\eta H,H+2\eta H)$. Write $h_\xi$ for the complete history up to $t_0$, and $n_0(y)$ for the number of points in it below $y$ excluding the hidden points. For $s\in[a_0/H,b_0/H]$ put
\[
 g(s,y)=\E_\xi F(s,h_\xi+\delta_y)-1-n_0(y)-sy .
\]
The unknown part of the immediate cost is exactly $U$. Relaxing the past count error to $C(1+x^\alpha)+\eta H$ requires adding only $\eta H$ to the upper bound in \eqref{mr:Vupper}. By $N_{h_\xi}(x)\ge t_0 x/2-C-\eta H$ the height selected by the optimal rule has mean at most $CH$. Thus the lower bound in \eqref{mr:V} likewise needs only an additional error of order $O(H^\alpha)$ and the subtraction of $\eta H$. At $s=b_0/H$, therefore, $g$ is negative with absolute value at least $H/4$. At $s=a_0/H$ it exceeds $H$. Both assertions hold uniformly for $y\in J$. For a fixed history the value is nonincreasing in $s$ and varies by at most $CH^2|\Delta s|$. The latter follows from the proof of the upper bound in Lemma~\ref{mr:deriv}, since stopping earlier saves at most $CH$ and a saving is possible only at heights at most $CH$. Thus $g$ is continuous and decreasing with the same bound on its variation. We no longer need the lower bound in the lemma.

For fixed $s,y$, moving one hidden point from left to right changes the continuation value by at most $2\eta Hs\le8\eta$. Reveal the independent positions one at a time. Successive conditional expectation differences are orthogonal and bounded in absolute value by this quantity, so
\begin{equation}\label{mr:variance}
 \operatorname{Var}_\xi F(s,h_\xi+\delta_y)\le64\eta^2 d .
\end{equation}
Now consider the high points after $t_0$. Again exclude all arrivals below $LH$ in this period except a single probe. The expected increment in continuation value due to later high points is at most $(4/H)\E Y_*\le C$ for all $\xi$. Here the mean suffices. Taking $L$ sufficiently large, we can require good count fluctuations of the later high points with arbitrarily high prescribed probability. For every $\xi$, premature selection of a high point costs more than 1, since the immediate cost is at least $t_0LH-\eta H-O((LH)^\alpha)$ and the continuation cost at most $4H+\eta H+O(H^\alpha)$.

\subsection{Finitely many labels and the number of probes}
Put $m_0=l+1$, including the stopped state. Divide $[d/2-\sqrt d,d/2+\sqrt d]$ into $m_0+1$ equal intervals and take the middle third of each. For sufficiently large $d$ every middle third has binomial probability at least $c_l>0$, and any two are separated by at least $4\delta_l\sqrt d$ for some $\delta_l>0$. The first claim follows because each integer in this central region has binomial probability at least $c/\sqrt d$ by Stirling's formula. For each middle third choose a state having joint probability at least $c_l/m_0$ with it. Two intervals must select the same state. Here the state is the label at the cut or the stopped symbol, since the $k$ lowest observations retained are the same for every $\xi$.

For each $y\in J$ take an interval of times for which $g(s,y)$ lies between these two middle thirds at distance at least $\delta_l\sqrt d$ from both. By the bound on variation this interval has length at least $c_l'\sqrt d/H^2$. For such $(s,y)$, if the sum of the absolute deviation of the continuation value from its mean and the increment due to later high points is less than $\delta_l\sqrt d/2$, the two groups of hidden bits require opposite actions, and an error costs at least $\delta_l\sqrt d/2$. By \eqref{mr:variance} and Chebyshev's inequality, choosing $\eta$ sufficiently small and then $H$ sufficiently large bounds the probability of an absolute deviation exceeding $\delta_l\sqrt d/4$ by $c_l/(8m_0)$. Both the Markov bound for the additional cost of high points and the probability of a bad high-point background can also be made at most this large.

Given the same state and later background, the simulated rule gives the same answer, with an arbitrary answer if already stopped. Before excluding bad events, its mean probability of error against the opposite actions required by these groups is at least $c_l/m_0$. A fixed positive lower bound remains after subtracting the three exceptional probabilities. To use a common loss in \eqref{mr:lowerperf} we must also examine selections before the probe. The loss for selecting a later high point is at least a constant times $H$. The early empty region guarantees only a constant loss. We therefore account for these errors separately.

Let $p$ be the conditional probability of having stopped by $t_0$ given the good early event. If $p$ reaches half the preceding lower bound on the mean error probability, premature stopping alone gives a lower bound $c_l H^{-2}$ by \eqref{mr:lowerperf}. If $p$ is smaller, retain only paths that survive the early period. Consider the conditional probability of a premature stop separately for each realization of the public data. If this probability reaches the fixed threshold on a set of realizations of probability at least one half, use the early bound. Otherwise apply the later test separately to each of the remaining realizations, of total probability at least one half. In the latter case the area available for probing is at least
$|J|\cdot c_l'\sqrt d/H^2$, and the density of having just one such point and no other point below $LH$ is a fixed positive constant. The conditional loss for an error is at least $c_l''\sqrt d$. Applying \eqref{mr:lowerperf} again gives
\[
 \E R_\pi-V\ \ge\ c_l H^{-2}\cdot
   \frac{\eta H\sqrt d}{H^2}\cdot\sqrt d\ \ge\ c_l' H^{-2}.
\]
where $d$ may depend on the public data and the last step uses \eqref{mr:low-d}. This proves the lower bound.

For the discrete transfer of the lower bound, require arrival number $\lfloor n/4\rfloor$ in the band to occur in $[3/16,1/2]$. The failure probability is still exponentially small. All hidden points are in the band, and $k$ lower public points have already arrived before the cut, so the decoding argument is unchanged. The upper-bound rule uses only the lowest $k$ values, and the mapping preserves order. Change the remaining duration at the cutoff to $M^{-2}$. The cost of surviving until the band becomes too narrow is at most $CM^4/n$. For $n\ge C_l(1+k)^{10}$ and large $k$, both $O(n^{-1/4})$ and $O(k^4/n)$ are $o(k^{-2})$. For small fixed $k$ we may increase the sample size requirement separately. This proves Theorem~\ref{mr:lowest-thm}.\hfill$\square$

\section{Consequences and points for verification}
\begin{enumerate}
\item With the running state on the strip limited to $b$ bits, taking $m=2^b$ gives regret of order $(1+b)^{-3}$. Allowing unlimited memory away from time $1/4$ does not change this order. The state count excludes the program itself, the work of computing conditional values and the clock.
\item In the discrete model with a fixed number $k\ge2$ of raw slots and a fixed finite number of labels, even without a storage ceiling the optimal regret is of order $(1+\log n)^{-3}$. The lower bound follows from the discrete form of \eqref{mr:r2} with $B_n=n$. The upper bound uses only two slots. This consequence leaves open the exact optimum with one slot.
\item Three steps are particularly susceptible to logarithmic losses. To bound survival one must estimate count fluctuations anew after removing a deterministic region. For very fine cells one must retain the small probability that the cell is occupied. In the height integral one must first take the second moment norm of the count error and then integrate over height. Without any one of these steps the present estimates do not directly yield summability in both ranges of \eqref{mr:shell}.
\item The lower-bound constants can be very small. Choose $D_0$, $L$ and $H$ in that order. Only the decoder sees the public background. The actual decision maker does not. At the probe we use conditional values from the original experiment without conditioning the decision on the absence of other low points later.
\item These results give matching orders. The existence of corresponding limiting constants, a computationally feasible procedure attaining this order and the precise cost of a single raw slot remain questions for further study. The analytic steps giving the exact cubic rate warrant independent peer review.
\end{enumerate}

\section{An explicit gap between one raw slot and full information}\label{one:lower}
In addition to the order comparisons above we compute a lower-bound constant. A single slot may retain any actual past height, optionally with its original date. At each new point one may only retain the stored value, clear the slot or overwrite it with the current height. We allow $l\ge1$ auxiliary labels that may be updated at arrivals, a clock and an independent read-only seed. There is no separate access to history or relative ranks. Denote the infima over this class on the strip and in the finite sample by $V_{1,l}$ and $V_{1,l,n}$, respectively, and the unrestricted finite-sample value by $V_n$. Thus $V_{1,1}=V_1$.

\begin{theorem}\label{one:explicit}
For every positive integer $l$,
\begin{equation}\label{one:lowerclaim}
 V_{1,l}-V>\frac{10^{-8}}l,\qquad
 \liminf_{n\to\infty}(V_{1,l,n}-V_n)>\frac{10^{-8}}l.
\end{equation}
\end{theorem}
\noindent This argument requires only that rank be at least 1 and uses no numerical certificate for the full-information value. The idea of two early arrivals and one later comparison comes from Rubtsov~\cite{rub}. We couple the high-point processes for different probe dates on a common probability space, so that varying the date introduces no jumps in the comparison function due to new arrivals. This lets us evaluate an explicit constant term by term. The actual optimal gap may be much larger.

\subsection{Properties needed to compare a single decision}
Write $s$ for the remaining duration, $h$ for the multiset of past heights and $F(s,h)$ for the minimum expected rank achievable with full information over the remaining period. Put
\[
 D(s,h,y)=F(s,h+\delta_y)-1-sy-N_h(y),\qquad N_h(y)=\#\{u\in h:u<y\}.
\]
Here $\delta_y$ denotes the addition of one point. Stop if $D>0$ and continue if $D<0$. For any rule of finite expected rank, the excess rank in expectation equals the expected sum of $|D|$ over wrong decisions while the rule is still active. We need only the lower-bound direction. Switch to the optimal rule after the first $k$ disagreements. The difference in expected ranks between consecutive switching rules is the expected $|D|$ at disagreement number $k$ on the actual path, counting zero if there is no such disagreement. Each switched rule has expected rank no greater than the original rule, so each finite sum of expected losses gives a lower bound. Section~2 gives the existence and measurability details. Disagreements before actual stopping are locally finite because the optimal rule can accept only bounded heights on any interval bounded away from the endpoint.

Multiplying all past heights by $c>0$ gives $ch$ and $F(s,ch)=F(cs,h)$, by reciprocal scaling of future heights and times. The value $F$ is nonincreasing when past points move upward, nondecreasing when past points are added, and nonincreasing in $s$. When two old points are each displaced by at most $1/4$,
\begin{equation}\label{one:move}
 |\Delta F|\le1-\exp(-s/2).
\end{equation}
We use this only when the two intervals swept out are disjoint. Under the same rule the rank changes by at most 1, and a change requires a future point in the union of these intervals. Interchanging the two histories gives the claim.

For $0<s'<s$ we also have
\begin{equation}\label{one:slope}
 0\le F(s',h)-F(s,h)\le(s-s')\,\frac{(F(s',h)-1)^2}{2s'}.
\end{equation}
Indeed, if no selection is made in the extra initial segment of the longer problem, the subsequent cost is at least $F(s',h)$ because past points have been added. If height $x$ is selected, the conditional cost is at least $1+s'x$. Integrate the possible saving $(F(s',h)-1-s'x)_+$ over all extra arrivals to obtain the bound. This also gives local Lipschitz continuity for a fixed history.

\subsection{Prefixes with exactly three low points}
Call points of height below 5 low and all others high. Fix $t_0=0.30$. Require exactly two low points in $[0,t_0]$, one in each of the following intervals.
\[
 I_1=[4,4.5),\qquad I_2=[4.5,5),\qquad w=|I_i|=1/2 .
\]
Denote their heights by $X_1,X_2$ without prescribing their arrival order. Given the dates, the heights are independent uniforms on their respective intervals. The third low point is the first low arrival after $t_0$, at time $t$ and height $y\in I_j$. Impose no restrictions after the third point. With the dates and heights of the first two points normalized to uniform probability measures on their respective intervals, the density factor for this part of the original distribution is
\begin{equation}\label{one:prefix}
 t_0^2 w^2\,\ee^{-5t}\dd t\dd y .
\end{equation}
The intervals distinguish the two marks, so no extra permutation factor is needed. Each path is counted by at most one such prefix.

Keep all high points before $t_0$. Take an independent unrestricted Poisson process of unit intensity with points $(u,v)\in(0,\infty)\times(0,1)$. For each possible $t>t_0$ use the same point set to construct the intervening high points, with dates and heights
\begin{equation}\label{one:coupling}
 t_0+(t-t_0)v,\qquad 5+u/(t-t_0).
\end{equation}
The absolute Jacobian is 1, so the high points have the correct law for each fixed $t$. This construction is used only to integrate \eqref{one:prefix}. The rule still acts in the original arrival order. Conditional on the early dates, high points and seed, the two unknown heights retain their original distribution, and the memory immediately after processing the second early point is independent of the probe date.

Write $h_t^{\rm hi}$ for all high-point heights in the two periods under this representation. Replacing the two unknown heights by $4.25,4.75$ and inserting $y$ gives
\[
 H_t(y)=h_t^{\rm hi}+\delta_{4.25}+\delta_{4.75}+\delta_y,\qquad
 g_y(t)=F(1-t,H_t(y))-1-(1-t)y .
\]
For $y\in I_j$ the actual gap $D$ differs from
$g_y(t)-(j-1)-\ind_{\{X_j<y\}}$ by at most $1-\exp(-(1-t)/2)$ in absolute value, by \eqref{one:move}. Shared endpoints and exact ties may be ignored.

\subsection{High-point backgrounds and probe windows}
For the policy with threshold $2/s$ and initial duration 1, the tail probability of the selected height is $P(v)=1-v/3$ for $v\le2$ and $P(v)=4/(3v^2)$ for $v>2$. With empty history this policy has expected rank $7/3$. Indeed, the remaining duration $r$ at stopping and the scaled height $x$ have joint law $2r\,\dd r\,\dd x/2$ for $0<r<1,0<x<2$. The selected point and future points contribute $2$ in expectation. The conditional expected number of lower past points is $\int_r^1(x/r-2/u)_+\dd u$, which integrates to $1/3$ under the preceding law. Thus $F(s,h)\le 7/3+\sum_{x\in h}P(sx)$. Require the high-point background to satisfy
\[
 Z=\sum_{x\in h_{0.52}^{\rm hi}}P(0.48 x)\le1.12 .
\]
Since $0.48\cdot5>2$, the mean and variance formulas for Poisson integrals give
\[
 \E Z=\frac{4\cdot0.52}{3\cdot0.48^2\cdot 5},\qquad
 \operatorname{Var}Z=\frac{16\cdot0.52}{27\cdot0.48^4\cdot 125}.
\]
The one-sided Chebyshev inequality gives this event probability at least $5871603/6887228>0.85$. Fix such a high-point background. For $t\le0.52$, the intervening high points in \eqref{one:coupling} are at least as high as at $t=0.52$. Thus all high points together contribute at most $1.12\{0.48/(1-t)\}^2$ to the simple policy.

Put $c_j=j-1/2$. In the table, $s_j$ and $e_j$ are the remaining durations at the beginning and end of the probe period, $\gamma_j$ is the window half-width, and $L_j$ bounds the rate of change.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$j$ & $s_j$ & $e_j$ & $\gamma_j$ & $L_j$\\
\midrule
1 & $0.60$ & $0.70/5$ & $0.24$ & 74\\
2 & $0.48$ & $0.34/5$ & $0.28$ & 64\\
\bottomrule
\end{tabular}
\end{center}
For every $y\in I_j$ we have
\begin{equation}\label{one:ends}
 g_y(1-s_j)<c_j-\gamma_j,\quad
 g_y(1-e_j)>c_j+\gamma_j,\quad
 1-\ee^{-s_j/2}<1/2-\gamma_j .
\end{equation}
The left side of the first inequality is at most
\[
 \frac43+1.12(0.48/s_j)^2+
  P(4.25s_j)+P(4.75s_j)+P(s_j y)-s_j y .
\]
This expression is maximized at the left endpoint for $y$ and is less than $0.251$ and $1.157$ in the respective rows. For the second inequality, count for each of the three specified past points the probability of having no lower future point, and add the selected point itself. This bounds the left side below by $3\exp(-5e_j)-5e_j$, which exceeds $0.789$ and $1.795$ in the respective rows. Thus the numerical value of $V$ is unnecessary.

For fixed $y$, $g_y$ is strictly increasing. If $t'>t>t_0$, the high points move downward but retain at least a fraction $b=(t-t_0)/(t'-t_0)$ of their original heights. Hence
\[
 F(1-t,H_t(y))\le F(1-t',H_{t'}(y))\le F(b(1-t'),H_t(y)).
\]
For the rightmost comparison on the compact time intervals in the table, $b(1-t')$ is bounded below by a positive constant uniformly in $t,t'$, and the counts in $H_t(y)$ have a uniform linear upper bound almost surely. Thus \eqref{one:slope} gives local Lipschitz continuity. Letting $t'\downarrow t$, we obtain almost everywhere on $|g_y(t)-c_j|\le\gamma_j$
\[
 g_y'(t)\le y+\frac{(s y+c_j+\gamma_j)^2}{2}
 \left(\frac1s+\frac1{0.7-s}\right)<L_j,\qquad s=1-t.
\]
It suffices to take $y=\sup I_j$ and compare the endpoints of $e_j\le s\le s_j$, since the square of an affine function divided by a positive affine function is convex. The bounds for the two rows are $55147/750$ and $30197/480$. This construction avoids jumps from new arrivals that would arise on differentiating along a single path in real time.
\subsection{Every premature stop also incurs a loss}
On the indicated time intervals put $m_j(t,y)=(\gamma_j-|g_y(t)-c_j|)_+$. If $m_j(t,y)>0$, then by \eqref{one:ends} the optimal action is to stop for $y<X_j$ and continue for $y>X_j$, and an error costs at least $m_j(t,y)$.

If the original rule selects a point before the probe, it also loses at least this amount. Indeed, before $t_0$ the immediate stopping cost is at least $1+0.7\cdot4$ and the continuation cost is at most
\[
 7/3+2P(0.7\cdot4)+1.12(0.48/0.7)^2 .
\]
The high-point sum already includes any high point that might be selected, so the gap exceeds $0.59$. From $t_0$ until the probe, only high points of height at least 5 can be selected and there are already two lower past points. Hence the immediate cost is at least $3+sy$, still using the remaining duration $s=1-t$ at the probe. After rejecting this high point at the earlier time, the continuation value is at most the true continuation value at the probe, since the latter includes this high point, further past points and the probe itself, with less time remaining. Thus the loss from a mistaken stop is at least
\[
 2-g_y(t)-(1-\ee^{-s_j/2})\ge m_j(t,y).
\]
Both comparisons are in the original problem conditional on the history at the time of decision. Retrospective path selection serves only to evaluate the integral and reveals no future information to the decision maker.

By the bound on the rate of change and \eqref{one:ends}, for each $y\in I_j$,
\begin{equation}\label{one:mass}
 \int_{1-s_j}^{1-e_j}\ee^{-5t}m_j(t,y)\dd t
 \ge \ee^{-5+5e_j}\gamma_j^2/L_j>10^{-5}.
\end{equation}
Indeed, the triangular function $(\gamma_j-|v-c_j|)_+$ integrates to $\gamma_j^2$, and under the substitution $v=g_y(t)$ the rate of change is at most $L_j$ on its support. The two lower bounds exceed $1.0561\cdot10^{-5}$ and $1.1596\cdot10^{-5}$, respectively.

\subsection{Accuracy of estimating two values from one slot}
Condition on a good high-point background, the dates of the two early low points and the independent seed. Start from a possible state immediately after processing the second low point, simulate the given subsequent high points up to the probe and predict whether to accept. If the simulation stops before the probe, predict arbitrarily. If the actual rule stopped earlier, assign it a default empty slot and an existing label and use the same prediction procedure. By the preceding subsection, an incorrect prediction implies a wrong action on the actual path costing at least $m_j(t,y)$.

Normalize the integrand on the left of \eqref{one:mass} to a probability density and average the simulated answer over $t$ with this weight to get $p_j(y)\in[0,1]$. Define
\[
 \widehat X_j=\inf I_j+\int_{I_j}p_j(y)\dd y .
\]
The true answer $\ind_{\{y<X_j\}}$ integrates over $I_j$ to $X_j-\inf I_j$. Hence the mean probability of error integrated over $y$ is at least $|\widehat X_j-X_j|$. The weights and predictions depend only on the supplied information, state and probe input. By \eqref{one:prefix} and \eqref{one:mass} the rank loss counted in this lower bound is at least
\[
 t_0^2w^2\cdot10^{-5}\cdot
 \E\big[|\widehat X_1-X_1|+|\widehat X_2-X_2|\big],
\]
where we still condition on the good background and dates and take expectation over the two independent uniform heights.

If the register retains its old contents after processing the second low point, these can depend only on the first arriving height given the background. If overwritten, the register contains the second arriving height. An empty slot depends on neither height. Both heights may determine the branch taken. With $l$ labels there are at most $3l$ branches. First estimate on the whole uniform rectangle for each branch. In the first two types of branch, at least one unknown is independent of the raw value used for prediction. Thus the probability that the sum of the two absolute errors is less than $w t$ is at most $2t$. On an empty-slot branch the prediction is a fixed point, and the area of the diamond gives a bound of $2t^2$. A union bound over branches gives $4lt+2lt^2$. Integration yields
\[
 \frac1w\E\!\left[\sum_{j=1}^2|\widehat X_j-X_j|\right]
 \ge\int_0^{1/(5l)}(1-4lt-2lt^2)\dd t
 \ge\frac{43}{375l}>\frac{0.11}{l}.
\]
Finally, multiplying by the probability of a good background gives
\[
 V_{1,l}-V\ge
 0.85\cdot0.30^2\cdot0.5^3\cdot10^{-5}\cdot\frac{0.11}{l}
 =\frac{1.051875\cdot10^{-8}}{l}.
\]

\subsection{Discrete limit}
Embed the finite-sample rule in the strip as in Section~10. Read and linearly rescale points of height at most $\lambda=n+n^{3/4}$. If no selection has been made by $1-n^{-1/4}/4$, switch to the simple rule. For a finite-sample rule of expected rank at most 5, the expected strip rank in the simulation exceeds that of the original rule by at most $O(n^{-1/4})$, and $V_n\le V$. We need not consider more costly rules.

One further check is needed. The simulator must also keep track of the index within the band. For the present comparison, when $n$ is sufficiently large all low points lie in the band and the probe period ends before the switch. Thus neither unknown height affects the indices, and the decoder can compute each index from the dates and high-point data. If the rule has already stopped by the second low point, use the default branch above. A stop forced by reaching $n$ marks before then is also premature. For surviving rules the available raw-value branches and number of labels are unchanged. Hence the same explicit lower bound applies to the simulator. Fixing $l$ and letting $n\to\infty$ proves Theorem~\ref{one:explicit}.\hfill$\square$

The constants in this section can be checked by rational arithmetic using \textnormal{anc/register\_gap.py}. For all lower bounds on $\exp(-x)$ we use the Taylor polynomial of degree 33 at zero, valid because the remainder is positive. The program checks only the scalar comparisons.

\clearpage\section*{Part II. Exact constants for retaining the lowest observations}
\section{Models and results}
On the unit-intensity Poisson strip $[0,1)\times[0,\infty)$, the observer sees the heights in order of arrival and must select one point on arrival, without recall. Its rank is 1 plus the number of points in the entire strip strictly below the selected height. Let $V$ be the minimum expected rank under full information, and let $T,Y$ be the time and height of the optimal selection. Put
\[
 \kappa=\lim_{s\downarrow0}s^{-2}\Pp(T>1-s)=\E Y/2 .
\]
We establish this identity below. It also appears in \cite{sinana}. We ask whether the additional expected rank incurred by forgetting past points can be expressed as an explicit multiple of $\kappa$.

Fix $0<\tau<1$ and a positive integer $l$. In the first model the observer faces an information constraint only once, at $\tau$. If still active, the observer receives the $k$ lowest past heights and their original dates, together with one of $l$ prescribed labels. The choice of label may depend on the entire past. Memory is unrestricted thereafter. Denote the optimal expected rank minus $V$ by $D_{\tau,l}(k)$. In the second model, at all times the observer may use only the $k$ lowest past heights and their dates, with no label. Write $D_{\allm}(k)$ for the corresponding difference. Both models allow a clock and an independent read-only random seed. The lowest observations are kept in a fixed order to preclude encoding by permutation. The computational cost of the program is excluded from the information budget.

\begin{theorem}[Leading constants]\label{le:main}
In the models above,
\begin{align}
 \lim_{k\to\infty}k^2 D_{\allm}(k)&=\frac{2\kappa}{5}=\frac{\E Y}{5},\label{le:all}\\
 \lim_{k\to\infty}k^2 D_{\tau,l}(k)&=4\kappa\tau^3 Q_l.\label{le:cut}
\end{align}
The constant $Q_l$ is given by the following Gaussian quantization problem, which is independent of the stopping problem. Let $\alpha_j$ be the unique root of $\tan x=x$ in $(j\pi,(j+1/2)\pi)$ for $j\ge1$. For independent standard normal variables $G_j$, put
\[
 Q_l=\inf_{c_1,\ldots,c_l\in\ell^2}
 \E\min_{1\le i\le l}\sum_{j=1}^\infty(G_j/\alpha_j-c_{i,j})^2.
\]
Quantization approximates a random vector by the nearest member of a finite set of predetermined vectors. In particular,
\begin{equation}\label{le:constants}
 Q_1=\frac1{10},\qquad Q_2=\frac1{10}-\frac{2}{\pi\alpha_1^2},
 \qquad Q_l\sim\frac{2}{\pi^2\log l}\quad(l\to\infty).
\end{equation}
\end{theorem}
With compression only at $\tau=1/4$ and no additional labels, the leading term of the regret is $\kappa/(160k^2)$, a fraction $1/64$ of that under the continuous restriction. In \eqref{le:cut} we fix $l$ and let $k$ grow. The limit in \eqref{le:constants} then lets $l$ grow. We make no assertion about arbitrary joint limits.

\subsection{Three scales in the proof}
Write the remaining time as $s=u/k$. The critical decisions about which heights to accept occur near $2/s$. The count of lower past points then fluctuates on the scale $\sqrt{k}$, and the optimal acceptance threshold has a random displacement on the same scale. Conditional on survival, half the squared prediction error for the threshold will yield the local loss in rank. Finally we weight this loss by the survival probability, approximately $\kappa s^2$, and integrate over time.

The proof draws on the value, survival and error estimates in Sections~2--7. We restate the formulas needed here and identify the required refinements. Part~I gives matching order bounds in general, and Part~II derives exact constants in the Poisson model. OpenAI Codex led the research and derivations throughout this paper. They have not yet undergone independent review.

\section{Approximating the survival event}\label{le:survival}
For a multiset $h$ of past heights, write $N_h(x)=\#\{z\in h:z<x\}$ and let $F(s,h)$ denote the optimal conditional expected rank with $s$ units of time remaining. Define
\[
 D(s,h,y)=F(s,h+\delta_y)-1-N_h(y)-sy .
\]
This is the cost of continuing minus the cost of stopping. The optimal rule stops when $D>0$, and at most one height gives a tie. Let $h_t$ denote the entire history before time $t$, retaining the full original path even after stopping. Write $\calA(s)$ for the event that the optimal rule is still active at time $1-s$.

\subsection{Estimates used below}
Fix $\beta=9/10$, write $N_t(x)=N_{h_t}(x)$ and let
\[
 Z=1+\sup_{0\le t\le1,\,x\ge0}
       |N_t(x)-tx|/(1+x^\beta).
\]
Let $\poly$ denote a fixed polynomial with positive coefficients that may be enlarged from one occurrence to the next. Sections~3--4 of Part~I establish the following facts. The tail probability of $Z$ is at most $C\ee^{-cz}$. On $j\le Z<j+1$ the optimal acceptance threshold lies in the range
\begin{equation}\label{le:tube}
 2/v\pm P_jv^{-\beta},\qquad v=1-t,\quad P_j=\poly(j).
\end{equation}
Indeed, the past count is close to $tx$ and the minimum expected cost when paying only for height is $2/v$. The two conditional costs cross near $2/v$. For any rule satisfying the same upper and lower threshold bounds on each layer, survival to remaining time $s$ requires the absence throughout $s<v\le1$ of points below $(2/v-P_jv^{-\beta})_+$. Denote this deterministic void condition by $E_j(s)$. Then
\begin{equation}\label{le:surv}
 \Pp(E_j(s))\le P_j' s^2,\qquad
 \Pp(Z\ge j\mid E_j(s))\le C\ee^{-cj}.
\end{equation}
Here $P_j'$ is also a fixed polynomial. The second bound uses the fact that the deleted area below height $x$ is at most $C(1+\log(1+x))$. Consequently the survival probability weighted by any fixed power of $Z$ is still $O(s^2)$.

\subsection{The terminal coefficient}
With no past points the optimal expected rank is invariant under a change in the total duration, since reciprocal rescalings of time and height preserve area and order. Keep the optimal rule up to time $1-s$, replace the remaining duration by $bs$ for fixed $b>0$, and use the optimal rule for this new interval if still active. The expected change in rank from paths on which a selection has already been made is $(b-1)s\E[Y\ind_{\calA(s)^c}]$. On paths still active, the fixed-history estimate in Part~I gives
\[
 F(bs,h_{1-s})-F(s,h_{1-s})
 =2(b^{-1}-1)/s+O_b(\poly(Z)s^{-\beta}).
\]
The slope of the historical count is $1-s$, so replacing the factor $1-s$ in the leading term by 1 introduces only a bounded error. Comparing optimal values and applying \eqref{le:surv} gives
\[
 0\le(b-1)s\E[Y\ind_{\calA(s)^c}]
   +2(b^{-1}-1)\Pp(\calA(s))/s+O_b(s^{2-\beta}).
\]
Finiteness of $\E Y$ follows from either the density bound for the selected height or the linear lower bound on the count. Divide by $s$ and take limits along any subsequence on which $\Pp(\calA(s))/s^2$ converges. Letting $b$ approach 1 from both sides gives a unique limit $\kappa=\E Y/2$, with $\kappa\ge1$. This argument agrees with the comparison by varying the terminal interval in sinana \cite{sinana}.

\subsection{Separating early information from the terminal void}
Take $s<\eta<1$. Let $\Aapp_\eta(s)$ be the event that $\calA(\eta)$ occurs and that during $s<v\le\eta$ there are no points of height $y<2/v$. Then
\begin{equation}\label{le:proxy}
 \lim_{\eta\downarrow0}\sup_{s<\eta}s^{-2}
 \Pp(\calA(s)\mathbin{\triangle}\Aapp_\eta(s))=0 .
\end{equation}
Indeed, on layer $j$ both events require $E_j(s)$. If they differ, a point must lie between the two boundaries of \eqref{le:tube} in the terminal interval. Conditional on $E_j(s)$, the available area there is at most $C P_j\eta^{1-\beta}$, which also bounds the probability. By \eqref{le:surv} first make the total contribution of $j>J$ arbitrarily small after division by $s^2$. For the remaining finitely many $j$, let $\eta$ tend to zero.

For fixed $\eta$, approximate the early event $\calA(\eta)$ by an event depending only on observations up to $1-\eta$ with heights $\le M$. Denote the approximation by $C_{\eta,M}$ and require the probability of the symmetric difference to tend to zero. This follows by taking conditional expectations with respect to increasing information and thresholding at $1/2$. Denote the resulting proxy for survival by $\Aapp_{\eta,M}(s)$. Put
\[
 c_{\eta,M}=\Pp(C_{\eta,M})/\eta^2 .
\]
Independence on disjoint regions gives
\begin{equation}\label{le:proxy2}
 \Pp(\Aapp_{\eta,M}(s))=c_{\eta,M}s^2,\qquad
 \Pp(\Aapp_{\eta,M}(s)\mathbin{\triangle}\Aapp_\eta(s))
 =(s/\eta)^2\Pp(C_{\eta,M}\mathbin{\triangle}\calA(\eta)).
\end{equation}
Thus for fixed $\eta$ we can first take $M$ sufficiently large and then decrease $\eta$ to make $c_{\eta,M}$ arbitrarily close to $\kappa$. For a fixed cut we always choose $1-\eta>\tau$.

\section{Comparing restricted and optimal rules}\label{le:policy}
Write $\calA_\pi(s)$ for the survival event of rule $\pi$. At a test point $(1-s,y)$, let $a_\pi(s,y)=1$ indicate acceptance and 0 continuation. Decisions use the actual history and available state just before inserting this point. Define
\[
 L(d,a)=d_+(1-a)+(-d)_+a,\qquad a\in\{0,1\}.
\]
This is the excess conditional rank of the chosen action over the optimal action at this step. For any rule with finite expected rank,
\begin{equation}\label{le:identity}
 \E R_\pi-V=
 \int_0^1\int_0^\infty\E\big[
 \ind_{\calA_\pi(s)} L(D(s,h_{1-s},y),a_\pi(s,y))\big]\dd y\dd s .
\end{equation}
Section~2 of Part~I considered rules that switch to the optimal policy after the $j$th disagreement and showed that the left side is at most the right side. Every such rule with a finite switching index has expected rank at most that of the original rule by conditional optimality after the switch. Thus the partial sums of successive differences are bounded by the left side. Letting the index increase and applying the summation formula for Poisson point processes gives equality. While the rule is active on an interval bounded away from the endpoint, disagreements other than a possible actual stop occur only at heights the optimal rule would accept. Hence they are locally finite. For a rule using an additional seed, first fix the seed and then average.

\subsection{Early stopping cannot change the leading term for near-optimal rules}
Suppose $\E R_{\pi_k}-V\le C/k^2$. Uniformly for $0<a\le u\le b<\infty$,
\begin{equation}\label{le:asymone}
 k^2\Pp\big(\calA(u/k)\setminus\calA_{\pi_k}(u/k)\big)\longrightarrow0 .
\end{equation}
We need only exclude paths on which the optimal rule is still waiting and the restricted rule has stopped. Write $s=u/k$. By \eqref{le:surv} we may discard $Z>J$ at a cost that, after division by $s^2$, tends to zero as $J$ grows.

Fix $\eta>0$. The probability of a first disagreement before $1-\eta$ tends to zero. Indeed, the probability of such a disagreement with $|D|>\delta$ is at most $C/(k^2\delta)$. At each time, $D$ decreases in height at a rate at least the remaining duration $v$, so the expected number of arrivals with $|D|\le\delta$ is at most $2\delta\log(1/\eta)$. First let $k$ grow, then let $\delta$ decrease to zero. For the optimal rule to survive to $s$ on $Z\le J$, the corresponding deterministic void condition must also hold over $s<v\le\eta$. This condition is independent of the early disagreement event and has probability at most $C_J(s/\eta)^2$. Hence the early interval does not affect \eqref{le:asymone}.

For the remaining early stops with $|D|>B$, \eqref{le:identity} bounds the unscaled probability directly by $C/(Bk^2)$. If $|D|\le B$, repeat the proof of \eqref{le:tube}, relaxing each of the two costs in $D$ by $B$. The distance from the test height to $2/v$ is then at most $C_{J,B} v^{-\beta}$. This band has area at most $C_{J,B}\eta^{1-\beta}$. Moreover, $\calA(s)$ on $Z\le J$ requires the full void condition $E_J(s)$. Conditional on this void, the probability of a point in the band remains bounded by its original area. Thus choose $J,B$ large, then $\eta$ small, and finally let $k\to\infty$.

\subsection{Rules for the upper bound}
In the single-cut model use the optimal rule before the cut. Thereafter retain the $k$ lowest pre-cut observations and replace all higher pre-cut points by a sequence starting above the $k$th lowest height $h_k$, with values $h_k+i/\tau$ for $i\ge1$. Add all actual post-cut points. In the running model make the same replacement at each $t>0$ using the current $k$ lowest observations and spacing $1/t$. Write $\sh_t$ for the resulting history. At $t=0$ use the empty history. The base rule accepts when $D(s,\sh_t,y)>0$. To exploit auxiliary labels we also allow, on a fixed window $a\le ks\le b$, the modified comparison
\begin{equation}\label{le:shift}
 D(s,\sh_t,y)+\sqrt{k}\,c_i(ks)>0 ,
\end{equation}
where the $c_i$ are predetermined bounded measurable functions and $i$ is the label retained at the cut. Use the base rule outside the window.

These substitute histories satisfy count bounds of the same form as the original path. Only the portion above $h_k$ changes, and its error is controlled by the original count error at the $k$th point, a constant and the error in subsequent increments. On the window a bounded multiple of $\sqrt k$ can also be absorbed into $C v^{-\beta}$. Thus \eqref{le:tube} and \eqref{le:surv} still hold for these rules. In particular they stop almost surely. In the running model decisions use the current $k$ lowest observations, which already exist before every positive time. On any interval bounded away from the endpoint the possible acceptance heights have a finite pathwise upper bound.

For these rules and fixed $\eta$, the probability of disagreement with the optimal rule before time $1-\eta$ tends to zero. In both models $h_k$ is at least the $k$th lowest height on the whole strip and thus tends to infinity almost surely. Hence for $s\ge\eta$ the height density estimate of Part~I bounds the difference in continuation values by
\[
 C_\eta\poly(Z)\int_{h_k}^\infty (1+x^\beta)x^{-3}\dd x\ \longrightarrow 0 .
\]
At any finite height the immediate costs eventually agree. Almost surely only finitely many points along the path can give disagreements, and the optimal rule has no ties. The window adjustment eventually lies outside this early interval. Applying the terminal band argument of \eqref{le:proxy}, taking $J$ large and $\eta$ small, gives the two-sided version for the upper-bound rules, uniformly on fixed $[a,b]$,
\begin{equation}\label{le:asymtwo}
 k^2\Pp(\calA(u/k)\mathbin{\triangle}\calA_{\pi_k}(u/k))\ \longrightarrow0 .
\end{equation}

\section{First-order expansion of the continuation value}\label{le:linear}
\subsection{Optimal selection with height as the sole cost}
With $s$ units of time left, take the first point below $2/v$, where $v$ is the remaining duration at its arrival. This minimizes the expected selected height, giving value $2/s$. See the truncated height problem in Section~3 of Part~I for the proof. Denote the selected height by $Y_0$. The normalized variable $A=sY_0/2$ has the representation
\[
 A=U/R,\quad U\text{ is uniform on }[0,1],
 \quad R\text{ has density }2r\ind_{\{0<r<1\}},
\]
where $U,R$ are independent. Thus
\begin{equation}\label{le:kernel}
 K(z):=\Pp(A>z)-\ind_{\{z<1\}}
 =\begin{cases}-2z/3,&0<z<1,\\ 1/(3z^2),& z\ge1.\end{cases}
\end{equation}
The convention at $z=1$ serves only to implement strict counting.

On the unit strip, another rule with mean height at most $2+\epsilon$ selects a different point from this optimal rule with probability at most $C\sqrt\epsilon$. At the first disagreement the loss is at least the current $|y-2/v|$. The probability of a disagreement of magnitude greater than $\delta$ is at most $\epsilon/\delta$, and the candidate arrivals for the remaining cases lie in a region of area at most $2\delta$. Take $\delta=\sqrt\epsilon$. In this comparison we can switch directly to optimal play at the first disagreement. The same comparison applies over duration $s$ after multiplying heights by $s$.

\subsection{Comparison for a fixed history}
In what follows, $u\in[a,b]\subset(0,\infty)$ ranges over a fixed compact interval. Write $s=u/k,t=1-s$ and, for a given past history, set
\[
 B_h(x)=\frac{N_h(kx)-tkx}{\sqrt k},\qquad
 R_h=1+\sup_{x\ge0}\frac{|B_h(x)|}{1+x^\beta}.
\]
Define $L_u(B)=\E B(2A/u)$, taking expectation only over the independent variable $A$ above. Then for some $\delta>0$, uniformly over $y\ge0$,
\begin{equation}\label{le:approx}
 F(s,h+\delta_y)=2t/s+\sqrt{k}\,L_u(B_h)+
                 O_{a,b}\big(k^{1/2-\delta}\poly(R_h)\big).
\end{equation}
First omit $\delta_y$, since adding one past point changes the value by at most 1. Under the rule minimizing expected height, the mean rank among future points alone is at most 3, giving the upper bound $2t/s+\sqrt k\,L_u(B_h)+3$. For the reverse inequality let $Y_*$ be the height chosen by the actual optimal rule. Its cost is at least
\[
 t\E Y_*+\sqrt{k}\,\E B_h(Y_*/k).
\]
For sufficiently large $k$ we have $t\ge1/2$. First use $N_h(kx)\ge tkx/2-k\poly(R_h)$ to obtain $\E Y_*/k\le \poly(R_h)$. Comparing the two bounds and using $|B_h(x)|\le R_h(1+x^\beta)$ and Jensen's inequality then gives
$0\le s\E Y_*-2\le k^{-1/2}\poly(R_h)$. On the same path, therefore, $Y_*$ and $Y_0$ differ with probability at most $k^{-1/4}\poly(R_h)$. By H\"older's inequality,
\[
 |\E B_h(Y_*/k)-L_u(B_h)|
 \le k^{-(1-\beta)/4}\poly(R_h).
\]
Substitution into the lower bound and the inequality $\E Y_*\ge2/s$ prove \eqref{le:approx} with $\delta=(1-\beta)/4$. This comparison uses only first moments.

\subsection{Moment bounds for random histories}
Put
\[
 R_k=1+\sup_{t\in[0,1],\,x\ge0}
 \frac{|N_t(kx)-tkx|}{\sqrt k(1+x^\beta)} .
\]
For both actual and substitute histories, $R_h$ is bounded by $C R_k$. For every fixed $p<\infty$ $R_k$ has uniformly bounded moments of order $p$, even after conditioning on any of the deterministic void conditions in \eqref{le:surv}. To see this, consider compensated counts on all subrectangles of a fixed rectangle $[0,1]\times [0,M]$ with lower left corner at the origin. The $L^p$ norm of the supremum of their absolute values for $p\ge2$ is at most $C_p(1+\sqrt{M})$. First work on a finite grid. For each height on the grid the compensated count is a martingale in time, and the maximum of the absolute values of these martingales is a nonnegative submartingale. Applying Doob's inequality once reduces the estimate to the maximum over heights at the final time. A second application in the height variable reduces the estimate to the $p$th moment of the compensated Poisson count on the full rectangle. Pass to a dense grid. After deleting a deterministic region, compensate first by the conditional mean and then restore the difference of at most $C(1+\log(1+M))$. Sum over $M=k,2k,4k,\ldots$ to conclude, using $\beta>1/2$.

Decomposition into layers using \eqref{le:surv} and Cauchy--Schwarz gives
\begin{equation}\label{le:Rk}
 \E[\ind_{\calA(s)} R_k^p]\le C_p s^2
\end{equation}
and the same bound for the upper-bound rules and for $\Aapp_\eta(s)$. For $\Aapp_{\eta,M}(s)$, fixing $\eta$ before increasing $M$, we may use a constant $C_{p,\eta}$ since conditioning only on the terminal void already gives the moment bound. The order of limits matters here.

\subsection{Local threshold}
Let $y_0=2/s$ and $y=y_0+\sqrt k\,w$. Define
\begin{equation}\label{le:T}
 T_k(u)=L_u(B_{h_t})-B_{h_t}(2/u)
 =\frac1{\sqrt k}\int_0^\infty K\left(\frac{u x}{2k}\right)
                  [N_t(\dd x)-t\dd x].
\end{equation}
Here $N_t(\dd x)$ is the counting measure of past points on the height axis. The equality follows from \eqref{le:kernel} by interchanging integrals. Replacing $h_t$ by $\sh_t$ gives a quantity denoted by $\widehat T_k(u)$. For $|w|\le B$ and $a\le u\le b$,
\begin{equation}\label{le:local}
 D(s,h_t,y)/\sqrt k=T_k(u)-w+o(1).
\end{equation}
The remainder tends uniformly to zero in first absolute moment under the measure $k^2\ind_{\calA(s)}\dd\Pp$. This also holds for the corresponding versions with substitute histories, the upper-bound rules and the two void approximations, with $\eta$ fixed in the limit. By \eqref{le:approx} and \eqref{le:Rk} we need only treat the count increment between $y$ and $y_0$ over a length at most $B\sqrt k$. By the rectangular maximal inequality above, any fixed-order norm of the supremum of absolute compensated counts over subintervals is at most $C_B(1+k^{1/4}+\log k)$. For the substituted part with boundary $h_k$, the increment incurs at most an additional grid rounding error and a compensated count on one subinterval, so the error still vanishes after division by $\sqrt k$. Decomposing into layers as in \eqref{le:Rk} proves the assertion. The algebraic term $2t/s-1-y_0=-3$ also vanishes after division by $\sqrt k$.

\section{Local loss equals half the squared prediction error}\label{le:risk}
\subsection{Origin of the squared loss}
Let $X$ have a finite second moment and let $\calI$ denote the visible information. For every real $w$ use $\calI$ to predict the event $X>w$. An error costs $|X-w|$ and a correct prediction costs zero. Since the difference between the conditional costs of the two decisions is $\E[X\mid\calI]-w$, the optimal decision compares the conditional mean with $w$. For any prediction center $m$,
\begin{equation}\label{le:square}
 \int_{\RR} L(X-w,\ind_{\{m>w\}})\dd w=(X-m)^2/2 .
\end{equation}
This is the area of a triangle between $X$ and $m$. Hence the minimum integrated expected loss is $\E\Var(X\mid\calI)/2$. We can also bound the error from restricting the calculation to $|w|\le B$. At each $w$ the optimal prediction has expected loss at most that from using center 0, so the contribution omitted in both tails is at most $\E[X^2\ind_{\{|X|>B\}}]/2$.

\subsection{Lower bound for admissible rules}
Fix $[a,b]\subset(0,\infty)$ and initially restrict \eqref{le:identity} to $s=u/k,\ y=2/s+\sqrt k\,w,\ |w|\le B$. Here $\dd y=\sqrt k\dd w,\ \dd s=\dd u/k$, and the rank difference contributes a factor $\sqrt k$, so the three factors cancel. In the regret multiplied by $k^2$, the remaining integration over paths is with respect to $k^2\ind_{\calA_\pi(s)}\dd\Pp$. For the lower bound it suffices to study sequences of rules with regret at most $C/k^2$. The base rule gives such an upper bound in Section~\ref{le:outside}.

Extend the action to a function of the visible data. In the cut model, if the rule stopped before the cut, set the label to a default value and still prescribe a post-cut answer from the visible data and that label. Assign arbitrary answers to invalid inputs. In the running model use the current $k$ lowest heights and their dates, the clock and the seed. Thus the answer agrees with the actual decision whenever the rule is still active. No additional label can transmit information on paths already stopped.

By \eqref{le:asymone} we may replace the survival indicator by $\ind_{\calA(s)}$ for a lower bound with error $o(1)$. Dropping paths on which only the restricted rule survives can only decrease the cost. Adding paths with the opposite survival pattern has vanishing effect by \eqref{le:Rk}, \eqref{le:approx} and Cauchy--Schwarz. Use \eqref{le:local} to replace the cost difference, since $L(d,a)$ is 1-Lipschitz in $d$. Finally replace $\calA(s)$ first by $\Aapp_\eta(s)$ and then by $\Aapp_{\eta,M}(s)$. By \eqref{le:proxy}, \eqref{le:proxy2} and the corresponding moment bounds, the resulting errors can be made arbitrarily small. Specifically, the first replacement is uniformly accurate for small $\eta$. For the second, fix $\eta$ and take $M$ sufficiently large. In subsequent calculations conditional on $\Aapp_{\eta,M}(s)$ the conditional distribution has total mass 1, with an external factor $c_{\eta,M}u^2$.

Thus on a fixed window the problem reduces to predicting $T_k(u)>w$ from the visible data. When applying \eqref{le:square}, we can first control the two omitted tails uniformly on $\calA(s)$ by \eqref{le:Rk}. The same higher moments and symmetric difference estimates justify both event replacements also for integrals weighted by $T_k(u)^2$. Hence we can finally let $B\to\infty$ without an error involving uncontrolled conditional moments.

\subsection{Upper bound for the constructed rules}
Using \eqref{le:asymtwo} in place of \eqref{le:asymone} turns each preceding step into an equality up to a controlled error. The upper-bound rules use \eqref{le:shift}. After normalization we may use the decision
\[
 \widehat T_k(u)+c_i(u)-w>0
\]
in its place. To pass from approximate costs to approximate decisions on $|w|\le B$, exclude the set where the substitute-history error in \eqref{le:local} exceeds $\delta$. Elsewhere the decision can change only within $\delta$ of the prediction center. Convergence in first absolute moment and higher moment bounds control the excluded set. The latter interval has length in $w$ at most $2\delta$ on each path. First let $k\to\infty$ and then $\delta\downarrow0$.

For the upper bound we also need to control the cost of the actual rule on $|w|>B$. By \eqref{le:approx} and $R_h\le C R_k$, for both actual and substitute histories, including the bounded shift on the window, the normalized difference between continuation and stopping costs satisfies
\[
 \left|D/\sqrt k+w\right|\le C_{a,b}\poly(R_k)(1+|w|^\beta).
\]
Thus differing signs require $|w|\le\poly(R_k)$, since $\beta<1$. Bounding the rank difference by enlarging the same polynomial, we see from the higher moments in \eqref{le:Rk} that the omitted contribution vanishes uniformly. The leading term on the window is therefore
\begin{equation}\label{le:prefactor}
 \frac{c_{\eta,M}}{2}\int_a^b u^2
 \E\!\left[(T_k(u)-\widehat T_k(u)-c_i(u))^2
          \,\middle|\,\Aapp_{\eta,M}(u/k)\right]\dd u
\end{equation}
for the indicated prediction centers. The unlabeled base rule uses $c_i=0$. Fix the window, $B$, $\eta$ and $M$, first let $k\to\infty$ and then remove the errors as above.

\section{Loss outside a fixed window}\label{le:outside}
We now justify the restriction to $a\le ks\le b$ in Section~\ref{le:risk}. Take $0<a<1<b$. For the base rule and rules using a bounded shift on a fixed window, the actual loss outside the window satisfies
\begin{equation}\label{le:off}
 \limsup_{k\to\infty} k^2\,\text{expected loss outside the window}
 \le C(a^2+b^{-1}).
\end{equation}
For a fixed bound $\sup_{u,i}|c_i(u)|\le B_0$ and adjustments confined to $[a,b]$, the constant can be chosen independently of $a,b$. Indeed, for each fixed window and $B_0$, once $k$ is sufficiently large we have $B_0\sqrt k\le s^{-\beta}$ throughout the window. Thus the polynomial in \eqref{le:tube} can eventually be chosen uniformly. The same analysis without a shift yields an $O(k^{-2})$ upper bound over the entire time interval.

To derive \eqref{le:off}, let $e(x)$ bound, uniformly over time, the absolute difference between actual and substitute past counts below $x$. We use two bounds. For $x<k/2$, if the number of points below $x$ in the entire strip is less than $k$, the error is zero. Otherwise both counts are at most $N_1(x)+x+1$. For $x\ge k/2$, a bound is
\[
 2+2\sup_{t\in[0,1],\,0\le z\le x}|N_t(z)-tz|
\]
since the current error arises from the increment from $h_k$ to $x$. Thus in either case we may take $e(x)=0$ or $e(x)\ge1$. Write
\[
 G_k(x)=\ee^{-c_0 k}+\sqrt{x}\ind_{\{x\ge k/2\}},
 \quad W_r(x)=\min(r,r^{-2}x^{-3}),
 \quad B_r=\min(r^{-2}k^{-3/2},r^{-1/2}).
\]
Conditional on the void event in Section~\ref{le:survival}, denote expectation by $\E_0$. For the point count $J_0$ in a rectangle of bounded area,
\begin{equation}\label{le:we}
 \E_0[\ind_{\{Z\ge j\}}(1+J_0)e(x)^2]\le C\ee^{-cj}G_k(x)^2.
\end{equation}
For the lower range use the exponential tail bound for a Poisson count of mean at most $k/2$ reaching $k$. For the upper range use the rectangular maximal inequality in Section~\ref{le:linear} and the bound on the deleted area. Apply H\"older's inequality in both ranges and choose $c_0$ sufficiently small. We obtain
$\int W_r G_k\le C B_r$. On $1/r\le y\le6/r$ we also have $G_k(y)\le C B_r$ since a nonzero second term implies $rk\le12$. Put $A_r=\int W_r e$. By the weighted triangle inequality in $L^2$, \eqref{le:we} still holds with $A_r,B_r$ in place of $e(x),G_k(x)$.

On $r/2<s\le r$ and $j\le Z<j+1$ the two continuation values differ by at most $P_j A_r$. To see this, use the optimal rule for each history on the other history and apply the upper bound $P_j W_s$ on the height density from Section~4 of Part~I, followed by $W_s\le4W_r$. Thus outside the window an error requires
\[
 |D(s,h_t,y)|\le e(y)+P_j A_r.
\]
For sufficiently small $r\le1/P_j'$, all heights giving errors lie in $[1/r,6/r]$. Fix a path and a test height $y$. Between successive arrivals below $y$ in this time interval, $D$ increases at a rate of at least $c/r^2$ by the fixed-history comparison in Section~3 of Part~I and monotonicity under the addition of past points. Let $J_0$ count new points below $y$ in this interval. The corresponding rectangle has area at most 3. The total duration of disagreements is at most $C(1+J_0)r^2(e(y)+P_j A_r)$. Multiply once more by the rank difference and by the upper bound $P'_j r^2$ on the probability of the void required for survival to the start of the interval. Applying \eqref{le:we} and integrating over height bounds the cost on this layer and interval by
\[
 \poly(j)\ee^{-cj}r^3 B_r^2
 =\poly(j)\ee^{-cj} k^{-2}\min((rk)^{-1},(rk)^2).
\]
If $r>1/P_j'$, both $s^{-1}$ and the heights of disagreement are at most $\poly(j)$. Where $e(y)=0$, use the fact that $D$ decreases in height at a rate of at least $s$. Elsewhere use $e(y)\ge1$. As in Section~7 of Part~I, the cost integrated over height is bounded by $\poly(j)(A_r^2+\int_0^{\poly(j)}e(y)^2\dd y)$. Its expectation weighted by the layer indicator is $\poly(j)\ee^{-cj}O(k^{-3})$, since whenever the second term of $G_k(y)$ is nonzero we have $k\le2y$.

Sum over layers and dyadic time intervals. Intervals intersecting $ks<a$ satisfy $kr<2a$, and those intersecting $ks>b$ satisfy $kr>b$. Summing geometric series at the two ends gives \eqref{le:off}.

\section{Unretained past points and the Gaussian limit}\label{le:limit}
Consider first a single cut. Denote the count on the old interval $[0,\tau]$ by $N^{\rm old}$ and the $k$th lowest height by $h_k$. The unretained points contribute the random function
\[
 X_k(u)=k^{-1/2}\int_{(h_k,\infty)}
       K(ux/(2k))\,[N^{\rm old}(\dd x)-\tau\dd x].
\]
For the base rule,
\begin{equation}\label{le:missing}
 T_k(u)-\widehat T_k(u)=X_k(u)+O(k^{-1/2}).
\end{equation}
Indeed, below any given height the count of the deterministic sequence differs by at most 1 from the mean count starting at $h_k$, so its effect on $L_u(B)$ and on $B$ at any fixed height is at most $k^{-1/2}$ in each case. The data visible without a label determine $\widehat T_k(u)$ completely.

\subsection{Quantization limit on a fixed window}
Under the proxy condition $\Aapp_{\eta,M}(u/k)$, reveal the $k$ lowest heights in the old interval and their dates, the random seed and all relevant post-cut history. On $h_k>M$ the event $C_{\eta,M}$ depends only on these revealed data. The void condition in the new interval also leaves the unknown old points unrestricted. Thus conditional on these data, the old points above $h_k$ still form a Poisson process of intensity $\tau$ with independent uniform time marks. This follows from independent increments after the $k$th arrival of the Poisson process on the height axis, irrespective of the time ordering.

Put $p=u/(2\tau)$, $z=\tau x/k$ and $\rho_k=\tau h_k/k$. Given the visible old data, the unretained contribution has the conditional law of
\begin{equation}\label{le:process}
 X_{k,\rho_k}^0(p)=k^{-1/2}\int_{\rho_k}^\infty K(pz)\,[\Pi_k(\dd z)-k\dd z],
\end{equation}
where $\Pi_k$ is a Poisson process of intensity $k$. For fixed $I=[a/(2\tau),b/(2\tau)]$, write $\HH_I=L^2(I,p^2\dd p)$ and denote by $\qerr_l(X;\HH_I)$ the minimum expected squared error when using $l$ deterministic vectors in this space to approximate $X$. Define
\[
 X^0(p)=\int_1^\infty K(pz)\dd W(z),
\]
where $W$ is standard Brownian motion. The stochastic integral here simply integrates a deterministic function against Gaussian white noise. The covariance of two such integrals is the inner product of their integrands.

For any deterministic sequence $\rho_k\to1$,
\begin{equation}\label{le:qconv}
 \qerr_l(X_{k,\rho_k}^0;\HH_I)\longrightarrow \qerr_l(X^0;\HH_I).
\end{equation}
Indeed, $\int_1^\infty\|K(\cdot\,z)\|_{\HH_I}^2\dd z<\infty$, with an upper bound $C\int_1^\infty z^{-3}\dd z$ by direct substitution. By the isometry for compensated Poisson integrals, replacing $\rho_k$ by 1 has vanishing mean squared cost. With lower endpoint 1, a process of intensity $k$ is the superposition of $k$ unit-intensity processes. Thus \eqref{le:process} is the sum of $k$ independent identically distributed centered square-integrable random functions divided by $\sqrt k$. Projecting onto any fixed finite-dimensional subspace, the ordinary multivariate central limit theorem gives the projected Gaussian limit. Second moments are exactly those of the corresponding Gaussian limit, so the projections can be coupled with that limit with vanishing mean squared distance. Indeed, use an almost sure representation of weak convergence and then convergence of expected squared norms to obtain uniform integrability. The expected squared norm of the orthogonal remainder is exactly that of the corresponding Gaussian remainder and vanishes as the projection spaces increase to a dense union. Finally use
\[
 |\qerr_l(X)^{1/2}-\qerr_l(X')^{1/2}|
 \le(\E\|X-X'\|^2)^{1/2}
\]
which holds for any coupling because the distance to a fixed finite set is 1-Lipschitz. The same convergence of expected losses holds for fixed centers.

\subsection{Why the object to be quantized is a function}
Within the time window, conditional on $C_{\eta,M}$ and the terminal void, the distribution of the visible old data and the label is independent of $u$. Indeed, $C_{\eta,M}$ is observable by $1-\eta$ and the subsequent void is independent. The label was fixed even earlier, at $\tau$. For a lower bound we may also reveal to the decision maker all post-cut information through $1-\eta$. On $h_k>M$, conditional on these visible data, the unknown contribution has law \eqref{le:process}. Information observed after $1-\eta$ is conditionally independent of the unknown contribution and the label, even under the corresponding terminal void condition. It therefore cannot improve conditional mean squared prediction. The label may use the dates of unknown points or other randomness, but for each given background it has only $l$ possible outputs.

By \eqref{le:square}, for each $u$ the optimal center is the conditional mean given the visible data and label. Upon integration over the window these conditional means give $l$ possible predictions of the same random function. Conditional on the visible data, the mean squared error of any such choice is at least the minimum expected squared distance to the nearest of $l$ deterministic functions. Conversely, at the cut one may send the index of the fixed center nearest to $X_k$. This requires no future data. Use \eqref{le:shift} on the window, taking $c_i(u)$ to be the value of this center at $p=u/(2\tau)$. We may first approximate arbitrary square-integrable centers by bounded measurable ones. Since the number of centers is fixed, this does not affect the infimum.

Conditional on a fixed event $C_{\eta,M}$ of positive probability, $\rho_k\to1$ in probability and the probability of $h_k\le M$ tends to zero. This follows directly from the law of large numbers along the height axis for the original process. On $h_k>M$, \eqref{le:qconv} applies to the random lower endpoint because it holds for every deterministic sequence tending to 1. For the lower bound we can discard $h_k\le M$. For the upper bound, this event and the event that $\rho_k$ is far from 1 have vanishing contributions by the moment estimates used in \eqref{le:Rk}, together with \eqref{le:missing} and boundedness of the centers. Thus the optimal leading term on the window in \eqref{le:prefactor} and its lower-bound counterpart is
\[
 4\kappa\tau^3 \qerr_l(X^0;\HH_I).
\]
The coefficient comes from $u^2\dd u=8\tau^3 p^2\dd p$ and the factor $1/2$ in \eqref{le:square}. Here we have already sent $M$ to infinity and $\eta$ to zero in that order and removed the finite truncation in $w$. To clarify the order of optimization, the lower bound holds for every near-optimal sequence with regret $O(k^{-2})$. For the upper bound, first fix arbitrary bounded centers, take the upper limit in $k$ and then let the cost of the centers approach the infimum on the window.

Since $\int_0^\infty v^2K(v)^2\dd v=4/45+1/9=1/5$, we have
\begin{equation}\label{le:trace}
 \E\|X^0\|_{\HH}^2=\int_1^\infty z^{-3}\dd z
          \int_0^\infty v^2 K(v)^2\dd v=\frac1{10},
 \qquad \HH=L^2((0,\infty),p^2\dd p).
\end{equation}
The expected squared norm outside the window tends to zero as the window expands. Thus the quantization error on the window converges to the quantization error on the full space. Together with \eqref{le:off} this gives \eqref{le:cut}, subject to the spectral calculation in the next section.

\subsection{Retaining only the lowest observations throughout}
Here only one prediction center is needed for each $u$, and no label need be carried across times. Set $t=1-u/k$ and let $h_k$ be the current $k$th lowest height. Conditional on $\Aapp_{\eta,M}(u/k)$ and on the lowest observations and their dates, on $h_k>M$ the remaining points on the height axis have conditional intensity
\[
 \lambda_s(x)=t-(\min(\eta,2/x)-s)_+,\qquad x>h_k.
\]
Indeed, restrictions before $1-\eta$ concern only heights below $M$, and a deterministic region is deleted in the terminal interval. Thus, given the visible data, the unknown part of $T_k(u)$ has variance
\[
 \frac1k\int_{h_k}^\infty K(ux/(2k))^2\lambda_s(x)\dd x .
\]
On $h_k\ge k/2$, using the sequence with spacing $1/t$ introduces additional conditional mean bias of order $O_{a,b}(k^{-1/2})$, since apart from rounding the effect of the deleted intensity is bounded by
$k^{-1/2}\int_{k/2}^\infty |K(ux/(2k))|\,2\dd x/x$. Under this proxy condition, $h_k/k\to1$ in probability. This follows directly from the rectangular estimates in Section~\ref{le:linear}, or by noting that the expected number of points deleted by the terminal void below height $O(k)$ is $O(\log k)$. The same moment bounds control the exceptional events. Thus the optimal predictor and the actual base rule have the same limiting mean squared error,
\[
 \int_1^\infty K(uz/2)^2\dd z.
\]
The moment bounds permit integration over $u$ on a compact window, after which we expand the window. By \eqref{le:trace} this gives the coefficient for $\tau=1,l=1$. This proves \eqref{le:all}.

\section{Eigenvalues of the covariance operator}\label{le:spectrum}
Define the integral operator with square-integrable kernel
\[
 A:L^2([1,\infty),\dd x)\longrightarrow\HH,\qquad
 (Af)(p)=\int_1^\infty K(px)f(x)\dd x .
\]
The covariance operator of the Gaussian random function $X^0$ is $AA^*$. Its nonzero eigenvalues, including multiplicities, coincide with those of $A^*A$. Indeed, $A$ and $A^*$ map between the corresponding eigenspaces. For $1\le x\le y$, write $t=x/y$. The kernel of $A^*A$ is
\[
 \int_0^\infty p^2K(px)K(py)\dd p
 =y^{-3}\int_0^\infty v^2K(tv)K(v)\dd v=\frac{x}{5y^4}.
\]
Splitting the last integral at $1,1/t$ gives three terms whose sum is
\[
 \frac{4t}{45}-\frac{2t}{9}\int_1^{1/t}v\dd v
       +\frac{1}{9t^2}\int_{1/t}^\infty v^{-2}\dd v
 =\frac{4t}{45}-\frac1{9t}+\frac t9+\frac1{9t}=\frac t5 .
\]
Apply the $L^2$ isometry $g(z)=f(1/z)/z$ for $0<z\le1$. The transformed operator is
\begin{equation}\label{le:green}
 (Bg)(z)=\frac{1}{5z^2}\int_0^z w^3g(w)\dd w
      +\frac{z^3}{5}\int_z^1 w^{-2}g(w)\dd w .
\end{equation}
Differentiating $h=Bg$, the terms from the moving endpoint cancel, giving
\begin{equation}\label{le:ode}
 -h''(z)+6h(z)/z^2=g(z),\qquad h'(1)+2h(1)=0 .
\end{equation}
Initially the derivatives are taken almost everywhere on intervals bounded away from 0. The equation then gives smoothness of the eigenfunctions. The function $h$ is square-integrable near zero. The solution under these conditions is unique since the general homogeneous solution is $c z^3+d z^{-2}$. Square integrability eliminates the second term, and the boundary condition eliminates the first.

For an eigenvalue $\lambda>0$, write $\omega=\lambda^{-1/2}$. We must solve
$-h''+6h/z^2=\omega^2 h$. With $x=\omega z$, a fundamental pair of solutions is
\begin{align*}
 f(x)&=(3/x^2-1)\sin x-(3/x)\cos x,\\
 g_0(x)&=(3/x^2-1)\cos x+(3/x)\sin x .
\end{align*}
This follows by direct substitution. Near zero $f(x)\sim x^3/15$ and $g_0(x)\sim3/x^2$, so only the first solution is admissible. Moreover,
\[
 xf'(x)+2f(x)=\sin x-x\cos x.
\]
Hence the positive eigenvalues must have the form $\lambda_j=1/\alpha_j^2$. Conversely every positive root gives a square-integrable solution satisfying the boundary condition. Uniqueness in \eqref{le:ode} makes it an eigenfunction of \eqref{le:green}. The function $\tan x-x$ increases on each branch, with exactly one positive root in each $(j\pi,(j+1/2)\pi)$ for $j\ge1$ and no others. The operator is compact and nonnegative. The eigenfunction expansion gives the law of $X^0$ in orthonormal coordinates as $(G_j/\alpha_j)_{j\ge1}$, ignoring the remaining directions of zero variance. This proves the quantization representation in the theorem, with
\[
 \sum_{j\ge1}\lambda_j=\frac1{10},\qquad
 \lambda_j\sim\frac1{\pi^2 j^2}.
\]

\section{One, two and many labels}\label{le:q}
Abbreviate $X=(\sqrt{\lambda_j}G_j)_j$. For a single label the optimal center is zero, so \eqref{le:trace} gives $Q_1=1/10$.

\subsection{Two labels}
Let event $E$ have probability $p\in(0,1)$. Splitting into $E$ and its complement and using the mean within each group reduces the mean squared error by
\[
 \frac{\|\E[X\ind_E]\|^2}{p(1-p)}.
\]
Project onto a unit vector in the direction of the mean in the numerator. The resulting scalar normal variable has variance at most $\lambda_1$. For fixed $p$ its unnormalized expectation over an event of that probability is maximized by taking the upper tail. Thus the numerator is bounded by $\lambda_1\ph(z)^2$, where $\tail(z)=p$. Also
\[
 \frac{\tail(z)\tail(-z)}{\ph(z)^2}
 =\int_{[0,\infty)^2}\ee^{-(u^2+v^2)/2}\cosh(z(u-v))\dd u\dd v
 \ge\frac{\pi}{2}.
\]
This follows by shifting the left and right tails to zero and symmetrizing. Splitting according to the sign of the first coordinate attains equality, so $Q_2=1/10-2\lambda_1/\pi$.

\subsection{Lower bound as the number of labels grows}
We give a proof to avoid relying on specialized Gaussian quantization theorems. Let $J$ be an encoding taking at most $l$ values and set $d_i=\E\Var(X_i\mid J)$. The minimum mean squared error given $J$ is $\sum d_i$. For the first $N$ coordinates, the information bound $\log l$ gives
\begin{equation}\label{le:information}
 \frac12\sum_{i=1}^N\log(\lambda_i/d_i)\le\log l .
\end{equation}
Specifically, the independent Gaussian coordinates have joint differential entropy $\sum \log(2\pi\ee\lambda_i)/2$. Conditional on the label the joint differential entropy is at most the sum of the individual conditional differential entropies. By maximality of Gaussian entropy at fixed variance and concavity of the logarithm, this sum is at most $\sum\log(2\pi\ee d_i)/2$. The difference between the two joint entropies is bounded by the discrete entropy of the label. The finite-dimensional conditional laws have densities, each bounded by the original density divided by the probability of its label for labels of positive probability. Thus the entropy comparison is well defined.

Put $L=\log l$, let $n$ be a positive integer and set $\theta=\lambda_{n+1}$ and $I_n=\sum_{i\le n}\log(\lambda_i/\theta)/2$. For $0<d\le\lambda_i$ the minimizer of $d+\theta\log(\lambda_i/d)$ is $\min(\lambda_i,\theta)$. Combining this with \eqref{le:information} and letting $N\to\infty$ gives
\[
 \sum_i d_i\ge n\theta+\sum_{i>n}\lambda_i+2\theta(I_n-L).
\]
By $\alpha_i=\pi i+O(1)$ and Stirling's formula,
$I_n=n+O(\log(n+1))$ and $n\theta\sim\sum_{i>n}\lambda_i\sim 1/(\pi^2 n)$. Taking $n=\lfloor L\rfloor$ gives $\liminf L Q_l\ge2/\pi^2$.

\subsection{Matching upper bound}
Fix $0<\delta<1/4$ and now take $n=\lfloor(1-\delta)L\rfloor$. On the first $n$ coordinates consider the joint law $X_i=Y_i+E_i$, where the $Y_i$ are independent with laws $N(0,\lambda_i-\theta)$, the $E_i$ are independent with laws $N(0,\theta)$, and the two families are independent. The information density is the logarithm of the ratio of the joint density to the product of the two marginal densities,
\[
 \iota(X,Y)=I_n+\frac12\sum_{i\le n}(X_i^2/\lambda_i-E_i^2/\theta).
\]
Under the joint law, except on an event of probability at most $C_\delta\ee^{-c_\delta n}$, we have
\[
 \|X_{1:n}-Y\|^2\le(1+\delta)n\theta,
 \qquad \iota(X,Y)\le I_n+\delta n/3 .
\]
Apply chi-square tail bounds separately to the two standardized sums of squares. Independence between the two sums is unnecessary.

Let $S$ be the set defined by these two inequalities. Except for a set of $X$ of exponentially small probability, the conditional probability given $X$ of membership in $S$ is at least $1/2$. For each such typical $X$, if we independently draw a center from the marginal distribution of $Y$, the density ratio implies that this center together with $X$ lies in $S$ with probability at least $\ee^{-I_n-\delta n/3}/2$. Draw $l-1$ independent centers and include the zero vector as well. Since $L-I_n-\delta n/3\ge c_\delta n$, the total probability of finding no such center is at most $C_\delta\ee^{-c_\delta n}$. On failure use the zero vector. By $\E\|X\|^4<\infty$ and Cauchy--Schwarz, the resulting failure cost is $o(1/n)$. Set all remaining coordinates to zero, which incurs an average cost equal to the tail sum. Hence some deterministic set of centers achieves
\[
 Q_l\le (1+\delta)n\theta+\sum_{i>n}\lambda_i+o(1/n).
\]
Letting $l\to\infty$ and then $\delta\downarrow0$ gives $\limsup LQ_l\le2/\pi^2$. This proves Theorem~\ref{le:main}.\hfill$\square$

\section{Scope and points for verification}
\begin{enumerate}
\item The results describe the decay of excess expected rank. The coefficient $\kappa$ can be expressed through the mean height of the unrestricted optimal selection and still depends on the full Robbins problem. This calculation does not determine the unrestricted optimal expected rank $V$.
\item For a single cut, the label is chosen at $\tau$ and used in every subsequent query. Choosing a separate set of optimal centers at each time would relax the memory constraint. Section~\ref{le:limit} therefore requires a single quantization of the entire unknown random function.
\item Three steps warrant particular scrutiny. First, \eqref{le:asymone} excludes selective early stopping on the scale $k^{-2}$. Second, the substitution for the selected height in \eqref{le:local} must also account for rare surviving paths. Third, conditional on the proxy event in \eqref{le:proxy2}, the unknown high points have different conditional intensities in the two models.
\item We give no error constants for finite $k$. A large-sample version for a fixed number of observations requires a separate transfer argument. Part~I provides one such transfer for the order bounds. With additional labels that can be updated throughout, the state changes over time. We do not give the exact leading term in that setting.
\end{enumerate}

\clearpage
\end{document}